\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Nm}{\operatorname{N}}

\newcommand{\F}{\mathbb F}

\title[Local factor selection and trace parameters]{Local factor selection in the Cauchy--Liouville--Mirimanoff family and irreducibility at sixteen times a prime}
\author{Vedran Men\dj u\v{s}i\'c}
\author{Santiago Pineda Montoya}
\date{1 January 2027}
\thanks{Research manuscript.}
\begin{document}
\begin{abstract}
We prove that the reduced Cauchy--Liouville--Mirimanoff polynomial
of index \(16p\) is irreducible over \(\Q\) for every prime \(p\).
At index \(17p\) we prove the same conclusion for \(p\le 700\,000\,000\)
and for \(p\equiv2\pmod3\) below \(2^{60}\). The trace polynomials at the base indices
sixteen and seventeen are both quadratic. Their local
factor degrees alone leave several possible rational factorizations.
We distinguish these possibilities by recovering coefficients at
both ends of a proposed factor and comparing them with sums over
its real roots. The method applies to every fixed multiplier
\(M\ge2\) under explicit local hypotheses. We also classify the
quadratic and cubic trace parameters, prove a sharp lower bound of
\(24\) for factor degrees from index \(26\) onwards, and establish
irreducibility at \(6p\) for every prime. The proofs include finite
computations in integer and finite-field arithmetic.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}
If a polynomial splits into several factors over \(\Q_p\), which
products of those factors can have rational coefficients? We study this question for the signed
Cauchy--Liouville--Mirimanoff family. The indices \(16p\) and \(17p\)
illustrate the difficulty particularly well. In both cases a
quadratic polynomial governs the local choices. At \(16p\) we can
exclude every proper choice. At \(17p\) precisely two types of
choice remain to be excluded for large primes.

For \(m\ge2\), write
\[
\begin{aligned}
 A&=X^2+X+1, & B&=X(X+1), & J&=A^3/B^2,\\
 F_m&=X^m+1+(-1-X)^m, & E_m&=F_m/(A^{e_m}B^{\delta_m}),
\end{aligned}
\]
where \(e_m\in\{0,1,2\}\) is congruent to \(-m\) modulo three and
\(\delta_m\in\{0,1\}\) is congruent to \(m\) modulo two.
For even \(m\) this gives the sum of three powers. For odd \(m\)
our numerator is the negative of \((1+X)^m-X^m-1\).
All irreducibility assertions are over \(\Q\) unless another
field is specified.

Let \(S_m(N)\) be the sum of the \(m\)th powers of the three roots
of \(T^3+NT+N\). Denote by \(G_m\) the primitive integral associate
of \(S_m(N)/N^{\lceil m/3\rceil}\) with positive leading coefficient.
The substitution \(N=-J(X)\) sends the roots of \(E_m\) to those
of \(G_m\). Proposition~\ref{allindex} shows that each irreducible
factor of \(G_m\) gives one irreducible factor of \(E_m\) of six
times the degree. In particular, we may study rational factorization
in the smaller coordinate \(N\).

The two quadratics central to this paper are
\[
  G_{16}(N)=N^2-24N+20,\qquad G_{17}(N)=N^2-5N+1.
\]
The congruence \(S_{Mp}\equiv S_M^p\bmod p\) explains why the
roots of \(G_M\) enter a question about index \(Mp\). Each simple
nonzero residue gives a group of \(p\) roots. In the cases of
interest, this group either stays together over an unramified
extension or separates into a linear factor and a factor of degree
\(p-1\). The freedom to take the linear factor from one group and
the larger factor from another is one reason the degree test alone
does not settle irreducibility.

\subsection{Small factors and prime powers}
Tzermias \cite{T1,T2} studied factors of low degree at prime
indices and isolated six possible sextics in the remaining prime
class. Our first question is how far a classification by degree
can go when the index is arbitrary. The last quadratic and cubic
parameters occur at \(m=19\) and \(m=25\), respectively.

\begin{introtheorem}[Small algebraic parameters]\label{main:small}
For \(m\ge2\) define
\(\mathcal D_m=\{[\Q(u):\Q]: S_m(u)=0,\ u\ne0\}\). Then
\[
\begin{aligned}
 2\in\mathcal D_m &\iff m\in\{12,14,15,16,17,19\},\\
 3\in\mathcal D_m &\iff m\in\{18,20,21,22,23,25\}.
\end{aligned}
\]
In each row \(G_m\) is irreducible of the indicated degree.
For every nonconstant \(P\in\Q[X]\),
\[
 P\mid E_m,\qquad (m=24\ \text{or}\ m\ge26)
 \qquad\Longrightarrow\qquad \deg P\ge24 .
\]
\end{introtheorem}

A fixed lower bound suffices to rule out small factors at arbitrary
indices. When \(m\) has a large prime divisor we can do more. The
next bound grows with that prime, and its exceptional set is
independent of the exponent.

\begin{introtheorem}[Prime-power multiples]\label{main:local}
For each \(M\ge2\) there is an effective finite set of primes
\(\Sigma_M\) such that for \(p\notin\Sigma_M\) and every \(a\ge1\),
\[
 P\mid E_{Mp^a},\qquad P\in\Q[X],\quad\deg P>0
 \qquad\Longrightarrow\qquad \deg P\ge2(p-2).
\]
For \(2\le M\le29\) or \(M=31\) the conclusion holds whenever
\(p>\max(M,3)\) and \(Mp^a\ge14\).
\end{introtheorem}

At \(M=6\) there is only one residue to consider, namely \(3/2\)
away from two and three. A first lift of the trace often suffices.
At level one the derivative settles the case even when the value
test fails. The higher powers of nineteen require a separate argument.

\begin{introtheorem}[The multiplier six]\label{main:six}
For every prime \(p\), \(F_{6p}\) is irreducible. The polynomial
\(F_{6p^a}\) is also irreducible in the following two ranges.
\[
 \begin{array}{ll}
 p<10^7,\quad p\ne19, & a\ge1,\\
 p=19, &1\le a\le8.
 \end{array}
\]
\end{introtheorem}
Karapetyan and Hambardzumyan \cite[Theorems 1.5 and 5.6]{KH}
study the geometry of the roots and give a sufficient criterion
at \(6p^a\). Theorem~\ref{pw:main} removes the root hypothesis
in that criterion. Their Example 5.9 and Remark 5.10 identify the
difficulty at nineteen. Our computation leaves open whether the
first lift can fail at other primes above the stated range.

\subsection{Which local factors can occur together?}
For \(m=Mp\) the local degrees give an initial list of possible
products. A rational factor must also have the same leading and
constant coefficients at every prime. Theorem~\ref{select:general}
uses these two integers to compare the choices at \(p\) with those
at an auxiliary prime. When \(M\) is a power of four, the prime
two supplies a particularly strong restriction on degrees.

\begin{introtheorem}[Powers of four]\label{main:dyad}
Let \(M=4^a\) with \(a\ge2\) and suppose that \(G_M\) is
irreducible. Outside an effective finite set of primes depending on \(M\),
\[
 \left.
 \begin{aligned}
 p&\equiv2\pmod3,\\
 p&\equiv-1\ \text{or}\ 3\pmod M
 \end{aligned}
 \right\}
 \quad\Longrightarrow\quad E_{Mp}\ \text{is irreducible}.
\]
The hypothesis on \(G_M\) holds for \(2\le a\le7\).
\end{introtheorem}

For the two quadratic polynomials introduced above, the first
coefficients at either end of a proposed factor give considerably
more information. At sixteen they remove the restriction on the
progression. At seventeen they force simultaneous vanishing at
both roots of the quadratic.

\begin{introtheorem}[Sixteen and seventeen]\label{main:pair}
For every prime \(p\),
\[
\begin{aligned}
 &E_{16p}\ \text{is irreducible},\\
 &E_{17p}\ \text{is irreducible if }\
 p\le700\,000\,000\quad\text{or}\quad
 \bigl(p\equiv2\pmod3,\ p<2^{60}\bigr).
\end{aligned}
\]
If \(E_{17p}\) is reducible, then
\[
 S_{17p}(N)=0\quad\text{in}\quad
 (\Z/p^2\Z)[N]/(N^2-5N+1).
\]
If in addition \(p\equiv2\pmod3\), then
\[
 17p=v^2-5v+1,\qquad v\in\Z_{>0},\qquad v\equiv5\pmod6 .
\]
\end{introtheorem}

\section{Proof strategy and dependencies}
Two features of the trace coordinate make the comparison possible.
First, all the roots of \(G_m\) are positive and simple. If a
rational factor has roots \(x_1,\ldots,x_d\) in this coordinate,
the adjacent coefficient ratios, up to sign, are
\[
       \sum_{i=1}^d x_i\qquad\text{and}\qquad
       \sum_{i=1}^d\frac1{x_i}.
\]
Both sums are bounded above by the corresponding sums for the
whole polynomial. Second, the local factors determine these same
quantities to high \(p\)-adic precision. Once denominators are
cleared, an interval shorter than the modulus contains at most
one integer in the prescribed residue class. Even when the degree
is large, only a few coefficients need to be recovered.

Theorems~\ref{alg:quad} and~\ref{alg:cubic} classify the two small
degrees by combining a height bound with finite modular tests.
Corollary~\ref{alg:24} gives Theorem~\ref{main:small}. The local
analysis in Theorems~\ref{alg:horizontal} and~\ref{alg:gap} then
leaves a choice between bounded degree and degree growing with
\(p\). Corollary~\ref{alg:linear} and Theorem~\ref{alg:uniform4}
eliminate the bounded alternative in Theorem~\ref{main:local}.
Theorems~\ref{rec:six} and~\ref{pw:main} treat the single residue
in Theorem~\ref{main:six}.

For the selection argument, the main steps are
Theorem~\ref{select:general} and the lift in Lemma~\ref{fixture}.
Theorem~\ref{dyadic} gives Theorem~\ref{main:dyad}, while
Theorems~\ref{even:proof} and~\ref{odd:main} give the two
large-prime arguments for Theorem~\ref{main:pair}.
Section~\ref{finite} supplies the finite certificates. Finally,
Theorem~\ref{recovery} describes how to recover the coefficients
for any fixed \(M\ge2\) under explicit local and size hypotheses.
Once the residues are given, each proposed selection requires
\(O_M(\log p)\) local arithmetic operations.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={align=center,font=\small},
box/.style={draw,rounded corners=2pt,inner sep=3pt,text width=4.25cm,minimum height=12mm},
ext/.style={box,draw=citeblue,dashed}, main/.style={box,thick,fill=black!6},
arr/.style={-{Stealth[length=1.8mm]}}]
\node[ext] (b00) at (0.00,-0.00) {Symmetry \ref{allindex}\\and Yamada \cite{Yam}};
\node[box] (b01) at (5.10,-0.00) {Endpoint bounds\\and finite tests};
\node[main] (b02) at (10.20,-0.00) {Theorem A\\Degrees two and three};
\draw[arr] (b00)--(b01);\draw[arr] (b01)--(b02);
\node[box] (b10) at (0.00,-1.58) {Invariant derivative};
\node[box] (b11) at (5.10,-1.58) {Newton polygons\\and Theorem A};
\node[main] (b12) at (10.20,-1.58) {Theorem B\\Degree growth};
\draw[arr] (b10)--(b11);\draw[arr] (b11)--(b12);
\node[box] (b20) at (0.00,-3.16) {Trace at $3/2$};
\node[box] (b21) at (5.10,-3.16) {First lift and\\higher lifts at 19};
\node[main] (b22) at (10.20,-3.16) {Theorem C\\Multiplier six};
\draw[arr] (b20)--(b21);\draw[arr] (b21)--(b22);
\node[box] (d0) at (0,-4.8) {Local lengths \ref{alg:horizontal}, \ref{alg:gap}\\Endpoint test \ref{select:general}};
\node[box] (d1) at (5.10,-4.8) {Unit classes at two\\Proposition \ref{local:two}};
\node[main] (d2) at (10.20,-4.8) {Theorem \ref{main:dyad}\\Powers of four};
\node[box] (e0) at (0,-6.4) {Complete classes\\Lemma \ref{fixture}};
\node[box] (e1) at (5.10,-6.4) {Norm \ref{even:constant}, \eqref{even:norm}\\Ends \ref{ends17}, short parts \ref{short17}};
\node[main] (e2) at (10.20,-6.4) {Theorem \ref{main:pair}\\\ref{even:proof}, \ref{odd:main} and \S\ref{finite}};
\foreach \v in {d,e}{\draw[arr] (\v0)--(\v1);\draw[arr] (\v1)--(\v2);}
\draw[arr] (d0)--(e0);
\end{tikzpicture}
\caption{The dashed box includes an external estimate. The last two rows use the local degree results and the orbit correspondence. Shading marks the main conclusions.}
\end{figure}
\section{The rational and geometric input}\label{rec:sec}
An irreducible sextic in the original variable corresponds to a
rational parameter in the trace variable. We first find all such
parameters by a recurrence calculation. The geometric argument
that follows explains why the six points above a parameter must
stay together in a rational factor.
\begin{theorem}[Rational trace zeros]\label{rec:trace}
For $m\ge2$ and $N\in\Q^\times$, $S_m(N)=0$ exactly for
\[
 (m,N)=(6,3/2),(8,4),(9,1/3),(10,15/2),(11,1),(13,2).
\]
\end{theorem}
\begin{proof}
Write $n=N$. Use $-\log(1+nz^2+nz^3)=\sum_{m\ge1}S_m(n)z^m/m$.
Expanding gives
\[
 S_m(n)=\sum_{\lceil m/3\rceil\le j\le\lfloor m/2\rfloor}
 \frac{m}{j}\binom{j}{m-2j}(-n)^j .
\]
The coefficients are integers by Newton's identities, or by writing
$m=2j+(m-2j)$ and using the binomial absorption identity. Thus negative
$n$ gives a positive sum. Suppose $n=a/b>0$ is in lowest terms.
Remove the lowest power and write $m=3k+i$ with $0\le i\le2$.

If $i=0$ the constant after removal is $3$, so $a\mid3$.
If $i=1$, divide further by $mk/2$. The normalized coefficient
of $(-n)^j$ is
\[
 \frac{2\prod_{s=1}^{2j}(k-s)\prod_{s=1}^j(k+s)}{(3j+2)!}.
\]
The coefficient at $j=0$ is one. For any prime $q\ge7$ dividing $a$,
$v_q((3j+2)!)\le(3j+1)/6<j$ for $j\ge1$. If $q=3,5$ and
$q^2\mid a$, use $(3j+1)/2<2j$ for $j\ge2$, and $v_q(5!)=1$
for $j=1$. If $4\mid a$, the two products contain $(2j)!j!$ as
a divisor. The numerator including $a^j$ has valuation at least
$3j+2$ for $j\ge2$ and at least four at $j=1$, exceeding the
denominator valuation. Each forbidden prime would make the normalized
sum one modulo $q$, whence $a\mid30$.
If $i=2$, divide by $m$. The coefficient of $(-n)^j$ is
$\binom{k+j}{3j}/(3j+1)$. For odd $q$ one has
$v_q(3j+1)<j$ for $j\ge1$, by coprimality at three and
$5^j>3j+1$ otherwise. Likewise $v_2(3j+1)<3j$. Hence $a\mid4$.

For even $m$ the leading coefficient in absolute value is two, so $b\mid2$.
For odd $m=2h+1$ it is $m$. Divide by $m(-n)^h$ and write the
coefficient of $(-1/n)^j$ as $\binom{h-j-1}{2j}/(2j+1)$.
For $j\ge1$ the bounds $5^j>2j+1$ and $3^{2j}>2j+1$, together with
oddness of the denominator, imply $b\mid3$. If $b=3$ then $3\mid m$
and $a=1$. These restrictions leave the fourteen rows below.

For $n=a/b$ let $\xi$ satisfy $\xi^3=-ab\xi-ab^2$ in the free
cubic algebra over $\Z$. The multiplication trace $Z_i$ of $\xi^i$
is $b^i S_i(n)$. For each row, $\xi^d\equiv c\bmod q$,
and $I$ lists all $0\le i<d$ for which $Z_i\equiv0\bmod q$.
In these positions $Z_i=0$ exactly. To check these statements start
with $(1,0,0)$ and iterate
$(x,y,z)\mapsto(-ab^2 z,x-abz,y)$, taking trace $3x-2abz$.
Compute through $d+\max I$ modulo $q^2$, and check the exact zeros
over the integers at the displayed indices.
\[
\begin{array}{r|rrr|l|l}
 n&q&d&c&I&Z_{i+d}/q\\\hline
1&47&46&1&1,11&25,21\\
2&71&70&1&1,13&8,66\\
3&11&10&1&1&3\\
4&79&78&1&1,8&9,46\\
5&61&60&1&1&28\\
6&23&11&22&1&22\\
10&19&18&1&1&18\\
15&283&47&45&1&194\\
30&97&32&1&1&39\\
1/2&19&18&1&1&17\\
3/2&71&35&70&1,6&40,56\\
5/2&31&30&1&1&3\\
15/2&29&28&1&1,10&2,18\\
1/3&131&65&130&1,9&75,21
\end{array}
\]
Write $\xi^d=c+qW$. In the localization at $q$, the element $\xi$
is invertible since $\xi^d$ reduces to a nonzero scalar. If $i\notin I$, then
$Z_{i+dh}\equiv c^h Z_i\not\equiv0\pmod q$ for $h\ge0$. For $i\in I$
and $h\ge1$ the binomial expansion gives
\[
 \frac{Z_{i+dh}}{qh c^{h-1}}
 \equiv \operatorname{Tr}(\xi^i W)=Z_{i+d}/q\not\equiv0\pmod q.
\]
Indeed terms of order $j\ge2$ have valuation at least
$j-1-v_q(j)\ge1$ since $q$ is odd. This completes the list.
\end{proof}
Thus $S_0=3,S_1=0,S_2=-2N$ and $S_{i+3}=-N(S_{i+1}+S_i)$.
The three quantities $X,1,-1-X$ have cubic $T^3-AT+B$.
Multiplying by $-A/B$ gives the normalized parameter $-J$, hence
$F_m=(-B/A)^mS_m(-J)$.
\begin{proposition}\label{allindex}
For $m\ge2$ the irreducible factors of $E_m$ correspond bijectively to the irreducible factors of $G_m$ over $\Q$, with degrees multiplied by six. All roots of $G_m$ are positive and simple.
\end{proposition}
\begin{proof}
Put $h=\lfloor m/2\rfloor-\lceil m/3\rceil$.
In the variable $x=-X$ the original polynomial is, up to sign, $K_m=x^m+(1-x)^m+(-1)^m$. The logarithmic expansion of the power sum of $X,1,-1-X$ has terms
\[
 \frac{m}{i+j}\binom{i+j}{i} A^i(-B)^j,\qquad 2i+3j=m .
\]
The least exponents are $e_m,\delta_m$ respectively, each attained once. Thus the reduced degree is $6h$. For $h=0$ there is nothing to prove.
The coefficients in Theorem~\ref{rec:trace} give $\deg G_m=h$. The angles $\theta\in(\pi/3,\pi/2)$ where
\[
 2\cos(m\theta)+(-1)^m(2\cos\theta)^m=0
\]
produce $h$ distinct values $N=-J(-x)$, where $x=e^{i\theta}/(2\cos\theta)$. The signs alternate at $j\pi/m$ for $\lceil m/3\rceil\le j\le\lfloor m/2\rfloor$, using the continuous endpoint values. The identity for $F_m$ above makes each value a root. They are distinct since $N=(s-1)^3/s^2$ increases for $s=|x|^2>1$.

The involutions $x\mapsto1-x$ and $x\mapsto1/x$ preserve the nontrivial roots and generate a group of order six preserving $J(-x)$. We obtain $2h$ vertical roots with $|x|=|1-x|>1$, including the conjugates. Inversion gives $|x|<1$, $|1-x|=1$, and reflection gives $|x|=1$, $|1-x|<1$. These exhaust the degree. On the three sets complex conjugation acts, respectively, by $1-x,x/(x-1),1/x$. Thus any Galois orbit meeting two sets is invariant under two distinct transpositions and hence the full group. Indeed a rational transformation sending a single member to a member preserves the orbit by Galois equivariance.

Suppose a Galois orbit lies on just one set. Transport it by the group to $|x|=1$, $|1-x|<1$. Its primitive integral irreducible polynomial $P$ is reciprocal with positive leading and constant coefficient $c$. Since $0<|P(1)|<c$, choose a prime $q\mid c$. The orbit under $x\mapsto x/(x-1)$ lies on the vertical rays. Denote its distinct irreducible polynomial by $R$. Both $P$ and $R$ divide $K_m$ over $\Q$. For even $m$, the primitive factor $P$ divides $K_m$ over $\Z$, so $c\mid2$. The transformed primitive polynomial $(x-1)^{\deg P}P(x/(x-1))$ also has constant coefficient of modulus $c$. Thus $c^2\mid2$, impossible.

For odd $m$, $P\mid K_m/x$ and $q\mid m$. Primitivity and $q\mid P(0)$ give a root $\xi$ with positive $q$-adic valuation by the Newton polygon. Its image $\xi/(\xi-1)$ has the same valuation. Write $r=v_q(m)$. The negative-slope edges of $K_m/x$ join consecutive vertices
\[
 (q^j-1,r-j),\qquad 0\le j\le r,\quad q^j<m .
\]
Indeed $v_q\binom mi\ge r-v_q(i)$ and equality holds at $i=q^j$ since $v_q(m-k)=v_q(k)$ for $1\le k<q^j$. Between successive displayed powers the heights are at least that of the left vertex. If $m=q^r$ the omitted last power leaves only heights at least one. Otherwise the last height is zero. Every descending edge drops by one. An edge of length $l$ thus accounts for $l$ roots of valuation $1/l$ and a single irreducible factor over $\Q_q$, since the denominator divides the degree of any such local factor. The two roots from $P,R$ would share that factor, contradicting coprimality over $\Q_q$. This proves full symmetry.

The six points above any parameter are now in the same Galois orbit. Since conjugate parameters are themselves permuted transitively, the factor correspondence follows.
\end{proof}
\section{The derivative at a fixed multiplier}\label{fibres}
The congruence \(S_{Mp^a}\equiv S_M^{p^a}\bmod p\) locates
the roots but loses the information carried by the derivative.
We recover that information by differentiating over the integers
and dividing by \(p^a\) before reduction. The normalized derivative
will determine the first nonconstant terms of the Newton polygons
in Section~\ref{alg:powers}.
For $M\ge2$ let $G_M(N)$ be the primitive integral associate with positive leading coefficient of $S_M(N)/N^{\lceil M/3\rceil}$. Write
\[
 \Phi_M(N)=\frac{-S_{2M}(N)^3}{8N^{2M}},\qquad
 L=Mp^a,\qquad a\ge1 .
\]
A prime in this section always satisfies $p>M$ and $p>3$. If $G_M$ is constant there are no classes to consider.

\begin{theorem}[An invariant criterion]\label{generic}
For each fixed $M$ one can effectively exclude a finite set of primes, independently of $a$, so that for every remaining prime and every nonzero root $\nu$ of $G_M$ in $\overline{\mathbb F}_p$,
\[
 (S'_L/p^a)(\nu)\ne0.
\]
In fact, outside the branch $4\nu+27=0$, vanishing implies
\begin{equation}\label{fr}
 \Phi_M(\nu^{p^a})=\nu .
\end{equation}
Here the prime denotes differentiation in $N$ before reduction and $S'_L/p^a$ is integral.
\end{theorem}
\begin{proof}
The formal logarithm used in Theorem~\ref{rec:trace} gives
\[
 S'_L(N)=-L[z^L]\frac{z^2+z^3}{1+Nz^2+Nz^3}.
\]
The three roots $t_i$ of $f(T)=T^3+\nu T+\nu$ are distinct away from the branch. Put $w_i=t_i^L$. In the residue field $\sum w_i=S_M(\nu)^{p^a}=0$. Implicit differentiation before reduction gives $t_i'/t_i=t_i^2/(\nu f'(t_i))$. Thus vanishing of the normalized derivative gives
\[
 0=\sum_i\frac{w_i t_i^2}{f'(t_i)}
   =-\frac{\nu}{3}\sum_i\frac{w_i}{f'(t_i)}.
\]
The last sum is the quadratic coefficient of the interpolating polynomial taking $t_i$ to $w_i$. Hence $w_i=b t_i+c$ and the trace forces $c=0$. All roots are nonzero, so $b\ne0$. The ratio of the cube of the second elementary symmetric function to the squared product is unchanged by common scaling. For the $w_i$ the second symmetric function is $-S_{2M}(\nu)^{p^a}/2$, proving \eqref{fr}.

To see that this gives a finite test, first note that every complex root of $G_M$ is positive real. Indeed set $h=\lfloor M/2\rfloor-\lceil M/3\rceil$. The coefficients in Theorem~\ref{rec:trace} give $\deg G_M=h$. The angles $\theta\in(\pi/3,\pi/2)$ where
\[
 2\cos(M\theta)+(-1)^M(2\cos\theta)^M=0
\]
produce $h$ distinct values $N=-J(-x)$, where $x=e^{i\theta}/(2\cos\theta)$. The signs alternate at $j\pi/M$ for $\lceil M/3\rceil\le j\le\lfloor M/2\rfloor$, using the continuous endpoint values. The identity for $F_M$ in Section~\ref{rec:sec} makes each value a root. They are distinct since $N=(s-1)^3/s^2$ increases for $s=|x|^2>1$.

At any such positive $N$ the real root is $-b$ with $0<b<1$ and $b^3=N(1-b)$. Let $\rho$ be the ratio of its modulus to that of a nonreal root. Then $\rho^2=b^3/N=1-b$ and
\[
 N=(1-\rho^2)^3/\rho^2.
\]
The $M$-th powers have trace zero and the corresponding ratio is $\rho^M$. The two conjugate powers cannot coincide, since then the real power would have twice their modulus. After common scaling to the normalized cubic, the parameter is $\Phi_M(N)$. Consequently
\[
 \Phi_M(N)=(1-\rho^{2M})^3/\rho^{2M}>N .
\]
For each irreducible factor $g$ of $G_M$ take the resultant
\[
 \operatorname{Res}_N\!\left(g(N),(8N^{2M})^{\deg g}g(\Phi_M(N))\right).
\]
It is a nonzero integer. A common root would force the second polynomial to vanish on every conjugate and thus at the largest root of $g$, contradicting strict increase in value. If \eqref{fr} holds, choose $g$ reducing to zero at $\nu$. It also vanishes at $\nu^{p^a}$, so the resultant is divisible by $p$. The branch adds only divisors of $\operatorname{Res}(G_M,4N+27)$, also nonzero. This proves the assertion for all $a$.
\end{proof}

\begin{theorem}[Nine multipliers]\label{nine}
For
\[
 M\in\{6,8,9,10,11,13,16,17,19\},\qquad p>M\text{ prime},\quad a\ge1,
\]
let $N$ be any integral lift of a root of $G_M\bmod p$ in an unramified extension of $\Q_p$. Then
\[
 S_{Mp^a}(N)\equiv0\pmod {p^2}
 \quad\Longrightarrow\quad
 v_p(S'_{Mp^a}(N))=a .
\]
In particular at $a=1$ no such lift is simultaneously a zero of the value and derivative modulo $p^2$.
\end{theorem}
\begin{proof}
For the first six multipliers the roots are $3/2,4,1/3,15/2,1,2$ respectively. The last three give $g=N^2-AN+B$ with $(A,B)=(24,20),(5,1),(7,3)$. None of the roots is zero modulo a prime $p>M$. For a quadratic class define
\[
 R_y(N)=\operatorname{rem}_g\big(-S_{2M}(N)^3-8y N^{2M}\big).
\]
If $\nu^{p^a}=\nu$ then $R_N(\nu)=0$ is necessary away from the branch. If $\nu^{p^a}=A-\nu\ne\nu$, then \eqref{fr} implies $R_{A-N}(A-\nu)=0$. A nonrational residue can only be a root of this linear remainder if both coefficients vanish. The contents for $16,17,19$ are
\[
 2^{35}\cdot5,\qquad 2^4\,3^2,\qquad 2^3\,11\,19.
\]
These exclude the second case. In the fixed case a nonrational residue likewise requires both coefficients of $R_N$ to vanish. The three contents are $2^{35}\cdot101,\ 2^3\cdot17,\ 2^7\cdot3^3$. At $101$ the first quadratic splits with roots $27,98$. The branch itself is rational.

For clarity, the following table gives all rational candidate primes greater than $M$ from the fixed resultant and branch, including repeated roots. For a linear $g$ use the resultant with the numerator before division.
\[
\begin{array}{r|l}
 M&p\\\hline
 6&11,71,79\\
 8&43,71,283\\
 9&17,89,263\\
 10&19,47,67,223,7039\\
 11&31\\
 13&47,349\\
 16&31,101,331,883,2549,294277,2321281\\
 17&89,193,257,593,474911\\
 19&37,41,73,107,379,1279,3861073
\end{array}
\]
Each candidate residue $\nu$ is checked at its integer representative $b$ via $S_{Mp}(b)/p\bmod p$. For each row the residues in the same order are
\[
\begin{array}{r|l}
 6&4,25,18\\8&23,17,25\\9&12,72,14\\
 10&10,38,60,170,637\\11&16\\13&37,324\\
 16&30,(26,10),268,651,1979,84845,1567777\\
 17&32,29,254,566,25001\\
 19&19,18,51,77,60,509,2616129
\end{array}
\]
At $101$ the representatives are $27,98$ in that order. These data are reproduced by binary exponentiation of $T$ to exponent $Mp$ modulo $(p^2,T^3+bT+b)$ and taking the trace $3u-2bw$ of $u+vT+wT^2$. The candidate residues are the roots where $R_N$ vanishes or $4N+27=0$, with the repeated roots at $31$ and $37$ also checked.

Finally $S_{Mp^a}(b)\equiv S_{Mp}(b)\bmod p^2$ for integral $b$. Indeed express the trace of a power of the integral companion matrix as a sum over closed walks. A primitive cyclic walk of length $k$ and weight $w$ contributes $kw^{Mp^a/k}$ if $k\mid Mp^a$. Lengths divisible by $p^2$ contribute zero modulo $p^2$. For $p\mid k$, $p^2\nmid k$, use $w^p\equiv w\bmod p$. For $p\nmid k$ use $w^{p^j}\equiv w^p\bmod p^2$ for $j\ge1$ by the binomial theorem. The value modulo $p^2$ is unchanged on replacing $b$ by any lift since $p\mid S'_{Mp^a}$ coefficientwise. All entries are nonzero, finishing the proof.
\end{proof}

\section{Algebraic trace parameters at arbitrary indices}
\label{alg:sec}
Write $P_m(N)=S_m(N)/N^{\lceil m/3\rceil}$ for $m\ge2$.
The primitive associate \(G_m\) has the same roots. To pass from
rational to quadratic parameters we need to bound two quantities
independently. The extreme coefficients of a proposed factor
restrict its possible denominators. An estimate for the argument
of an algebraic power then bounds the index \(m\). We develop
both estimates in arbitrary degree so that they can also be used
in Sections~\ref{alg:cubics} and~\ref{alg:quartic}.

\begin{theorem}[Quadratic parameters]\label{alg:quad}
For $m\ge2$ and $[\mathbb Q(N):\mathbb Q]=2$, the equation $S_m(N)=0$
holds exactly when $N$ is a root of the polynomial in the corresponding row.
\[
\begin{array}{r|l|r}
 m&G_m(N)&\operatorname{disc}(G_m)\\\hline
 12&2N^2-24N+3&552\\
 14&2N^2-35N+14&1113\\
 15&15N^2-50N+3&2320\\
 16&N^2-24N+20&496\\
 17&N^2-5N+1&21\\
 19&N^2-7N+3&37
\end{array}
\]
Consequently for every $m\ge20$ all rational irreducible factors
of the reduced signed polynomial have degree at least $18$.
Both the threshold and the degree are sharp.
\end{theorem}

We first give estimates for arbitrary degree. Let
$f(N)=aN^d+\cdots+(-1)^d b$ be a primitive irreducible factor of
$G_m$ with $a,b>0$. The sign convention follows from positivity of all
roots. Put $L(u)=\operatorname{lcm}(1,\ldots,u)$ and
$L_{\rm odd}(u)=L(u)/2^{\lfloor\log_2 u\rfloor}$.

\begin{lemma}[Two endpoint bounds]\label{alg:ends}
For $m\ge2$ and $d\ge1$ one has
\[
 a\mid\begin{cases}2&m\text{ even},\\
 \gcd(m,L_{\rm odd}(2d+1))&m\text{ odd},
 \end{cases}\qquad
 b\mid\begin{cases}
 3&m=3k,\\
 \gcd(mk/2,L(3d+2)/2)&m=3k+1,\\
 \gcd(m,L(3d+1))&m=3k+2.
 \end{cases}
\]
\end{lemma}
\begin{proof}
The absolute extreme coefficients of $P_m$ are $2$ or $m$ at the
leading end and $3,mk/2,m$ respectively at the constant end by the
logarithmic expansion of the power sum. Apply Gauss's lemma.

For the finer assertion fix a prime $q$ and write
$w_\lambda(\sum c_j Z^j)=\min_j(v_q(c_j)+\lambda j)$,
where $\lambda>0$. It is additive on products, by taking the
first minimizing index in each factor. Suppose $P$ is an integral
polynomial with nonzero constant coefficient, and that the coefficients
of $P/P(0)$ satisfy
\[
 v_q(c_j)\ge\epsilon-\log_q(uj+v).
\]
Take $\lambda=u/((ud+v)\log q)$. The tangent inequality for
$-\log_q(ux+v)$ at $x=d$ gives
$w_\lambda(P/P(0))\ge\epsilon-\log_q(ud+v)+\lambda d$.
For a primitive factor $f$ with integral complementary factor, take a
coefficient of $f$ prime to $q$ at some index $i\le d$, and use the
constant term of the normalized complement. This gives the upper bound
$-v_q(b)+\lambda d$, hence $v_q(b)\le\log_q(ud+v)-\epsilon$.
This argument avoids any coprimality assumption on the two endpoints.

At $m=3k+1$ the denominators of the normalized coefficients divide
$D_j=(3j+2)!/(2(2j)!j!)$ by the positive trace expansion.
For each $Q=q^r$, $r\ge1$,
\[
 \left\lfloor\frac{3j+2}{Q}\right\rfloor-
 \left\lfloor\frac{2j}{Q}\right\rfloor-
 \left\lfloor\frac{j}{Q}\right\rfloor\in\{0,1\}.
\]
To reach two, both $j$ and $2j$ would be $-1\bmod Q$.
Thus the preceding estimate applies with $(u,v)=(3,2)$ and
$\epsilon=v_q(2)$. At $m=3k+2$ the denominators divide $3j+1$,
so take $(3,1)$ and $\epsilon=0$. At odd $m=2h+1$ the reverse
polynomial after constant normalization has coefficients
$(-1)^j\binom{h-j-1}{2j}/(2j+1)$, giving $(2,1)$ and $\epsilon=0$.
The leading coefficient already divides the odd number $m$.
\end{proof}

For $d\ge2$ set $A_d=L_{\rm odd}(2d+1)$. Given $T>0$ with
$(1-e^{-2T})^3 e^{2T}\le A_d^{-1/d}$, define
\[
 C(d,T)=2.76701\left(\frac{9\pi+\log A_d}{T}+2d\right)
         +\frac{0.12945}{T}.
\]
\begin{lemma}[Uniform bound for the index]\label{alg:height}
If $G_m$ has a factor as above with $d\ge2$, then
\[
 m<\frac{0.05}{T}+C(d,T)\,[3d(\log m+0.72)]^2 .
\]
In particular we obtain the bounds
\[
 \begin{array}{c|r|r|r|r}
 d&A_d&T&\text{upper bound on }C(d,T)&\text{upper bound on }m\\\hline
 2&15&0.350&257&2\,200\,000\\
 3&105&0.326&297&6\,600\,000
 \end{array}
\]
In every degree $d\ge2$ one has $m<(3370+380d)d^2(\log m+0.72)^2$.
\end{lemma}
\begin{proof}
Below fourteen the degree condition allows only $m=12$ and $d=2$.
Here the asserted bounds hold directly, since $T<1$ and
$C(d,T)>2d$. Thus take $m\ge14$. For the roots $N_j$ of $f$,
write the corresponding ratios of the smaller to the larger modulus
of a cubic root as $\rho_j=e^{-t_j}$, with $t_j>0$. Thus
$N_j=(1-e^{-2t_j})^3 e^{2t_j}$ by the real-root argument of
Theorem~\ref{generic}. Since $\prod N_j=b/a\ge1/A_d$ by
Lemma~\ref{alg:ends}, the maximum $t=\max t_j$ is at least $T$.

Use a parameter attaining $t$ and take $\alpha$ to be the ratio of its
two nonreal cubic roots, choosing positive argument. Its primitive
polynomial up to sign is
\[
 B^{2d}f(-A^3/B^2),\qquad A=X^2+X+1,\qquad B=X(X+1).
\]
Indeed each of the $d$ conjugate parameters gives six ratios. The full
symmetry proved in Proposition~\ref{allindex} puts the six in a single
Galois orbit over each parameter, and the parameters are conjugate.
The pullback has leading coefficient of absolute value $a$. It is
primitive since the summands $A^{3i}B^{2(d-i)}$ have distinct degrees
with unit leading coefficients modulo every prime. The six moduli
in each fiber are $1,1,\rho_j,\rho_j,\rho_j^{-1},\rho_j^{-1}$.
This gives the absolute logarithmic height and also excludes torsion.
\[
 6d\,h(\alpha)=\log a+2\sum_j t_j\le\log A_d+2dt.
\]

The trace relation gives $|1+\alpha^m|=e^{-mt}$. Take the odd
integer $l$ nearest $m\arg(\alpha)/\pi$. Since $0<\arg(\alpha)<\pi$,
we may take $1\le l\le m$. For $\Lambda=m\log\alpha-l\pi i$
with principal logarithm, the chord length gives
$|\Lambda|\le(\pi/3)e^{-mt}$ by concavity of sine on $[0,\pi/6]$.
Apply Yamada \cite[Theorem 1.2, (1.14)]{Yam} with $D=3d$,
$b_2=m$, $b_1=2l$, $a_*=9\pi+6d h(\alpha)$. Here
\[
 b'=|b_1|/a_*+|b_2|/(9\pi)\le m/(3\pi),
\]\[
 H=\max\{17,D,D(\log b'+2.96)+0.01\}\le3d(\log m+0.72).
\]
The estimate uses $d\ge2$, $m\ge14$, and
$2.96-\log(3\pi)<0.717$. Combining
$\log|\Lambda|>-(2.76701a_*+0.12945)H^2$ with the upper bound
and dividing by $t\ge T$ proves the inequality.

The displayed numerical cutoffs follow by substitution since
$m/(\log m+0.72)^2$ increases for $m\ge14$.
For general $d$, $L(n)\le4^n$ follows inductively from
$L(n)\mid L(\lceil n/2\rceil)\binom{n}{\lfloor n/2\rfloor}$.
Indeed each prime power larger than $\lceil n/2\rceil$ and at most
$n$ supplies a factor of its prime in the binomial. At odd $n$ use
the two equal central coefficients to bound the binomial by $2^{n-1}$.
Thus $A_d\le16^d$ and we may take $T=0.21$, giving
$C(d,T)<374+42.1d$. This implies the last bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{alg:quad}]
For $m<14$ the only possible index is twelve. Direct expansion gives
$S_{12}=N^4(2N^2-24N+3)$ with discriminant $552$ for the quadratic.
For the remaining indices write $f=aN^2-cN+b$.
By the two lemmas we need only
$14\le m\le2\,200\,000$, $a\mid2$ for even $m$ or
$a\mid\gcd(15,m)$ for odd $m$, and $b\mid\gcd(420,|P_m(0)|)$.
No additional pruning is used. At each prime $q$ below, reduce
$N^2=uN-r$ with $r=b/a\bmod q$ and try every $u\in\mathbb F_q$.
The index survives for these endpoints if at least one choice gives
$S_m=0$ in the two-dimensional quotient, including multiplicities.
Indeed $q\nmid ab$ and $u=c/a$ is necessary for an actual factor.
Compute using $S_0=3,S_1=0,S_2=-2N$ and
$S_{j+3}=-N(S_{j+1}+S_j)$.
The counts refer to triples $(m,a,b)$ in succession.
\[
\begin{array}{c|rrrrrrr}
 q&\text{start}&11&13&17&19&23&29\\\hline
 \#&11471371&1534303&307680&66995&37905&4832&2236\\[3pt]
 q&31&37&41&43&47&53&59\\\hline
 \#&1952&994&981&892&78&14&7
\end{array}
\]
The survivors are
\[
 (14,1,7), (14,2,14), (15,5,1), (15,15,3),
 (16,1,20), (17,1,1), (19,1,3).
\]
At those five indices $P_m$ itself is quadratic. Direct expansion
and removal of content gives the table of Theorem~\ref{alg:quad}.
The discriminants are positive nonsquares. The codes
\texttt{quad.cpp} and \texttt{quad\_alt.cpp} independently reproduce
all counts. The second uses the normalized recursion
$P_m=-P_{m-3}-N^{[3\mid m]}P_{m-2}$ with $P_0=3,P_1=0,P_2=-2$,
then powers of the companion matrix for the sparse checks.
The rational list, the quadratic classification and the sixfold degree
transfer give the assertion for $m\ge20$. The invariant has degree two
at nineteen and degree three at twenty.
\end{proof}
\section{Cubic parameters and a sharp degree bound}
\label{alg:cubics}
In degree three a modular factor can have a repeated root even
when its characteristic-zero roots are distinct. A test that keeps
only the set of residual roots discards part of the divisibility
condition. We therefore carry out the recurrence in the quotient
by the entire proposed cubic. Lemma~\ref{alg:height} bounds the
range of indices for this computation. The argument applies
without any restriction on the prime divisors of \(m\).
\begin{theorem}[Cubic parameters]\label{alg:cubic}
Let $m\ge2$ and $[\mathbb Q(N):\mathbb Q]=3$.
Then $S_m(N)=0$ if and only if $N$ is a root in the corresponding row.
The last column gives a prime of irreducible reduction.
\[
\begin{array}{r|l|r}
m&G_m(N)&q_0\\\hline
18&2N^3-63N^2+90N-3&5\\
20&2N^3-80N^2+175N-20&3\\
21&21N^3-196N^2+147N-3&2\\
22&2N^3-99N^2+308N-77&23\\
23&N^3-12N^2+14N-1&3\\
25&5N^3-75N^2+126N-20&19
\end{array}
\]
\end{theorem}

\begin{proof}
The degree formula $h_m=\lfloor m/2\rfloor-\lceil m/3\rceil$
excludes $m<18$ and $m=19$. For $m=18$ the power sum is
$N^6(-2N^3+63N^2-90N+3)$. The primitive cubic has no root
modulo five. For $m\ge20$, Lemma~\ref{alg:height} gives
$m<6\,600\,000$. We check the larger range through $7\,200\,000$.
For a primitive cubic $aN^3-cN^2+eN-b$ the necessary conditions from
Lemma~\ref{alg:ends} are covered by taking
\[
 a\mid\begin{cases}2&m\text{ even},\\
 \gcd(105,m)&m\text{ odd},\end{cases}
 \qquad b\mid\gcd(27720,|P_m(0)|).
\]
Here $27720=L(11)$ includes the full power of two in $L(10)$.
The possible common divisors of $a,b$ are retained.

For each successive prime $q\ge13$, both endpoints are units. Put
$r=b/a\bmod q$. Keep a triple $(m,a,b)$ if there exist
$s,t\in\mathbb F_q$ such that $S_m=0$ in
\[
 R=\mathbb F_q[N]/(N^3-r-sN-tN^2).
\]
A genuine factor gives $s=-e/a$, $t=c/a$. All $q^2$ pairs are
allowed, including those for which the modulus has repeated roots.
The test requires the three coefficients of the remainder to vanish.
The choices at different primes may be unrelated. This can only
enlarge the surviving set.

For clarity, with coordinates in the basis $1,N,N^2$,
multiplication by $-N$ sends $(x,y,z)$ to $(-rz,-x-sz,-y-tz)$.
In $R[T]/(T^3+NT+N)$ compute $T^j=u+vT+wT^2$ by binary powering.
Then $S_j=3u-2Nw$ by the initial values and recurrence.
For the dense part one may start at any $j$, use multiplication
by $T$ twice, then use $S_{i+3}=-N(S_i+S_{i+1})$ throughout
the block. These identities hold over the quotient ring without any
separability condition. The successive counts of triples are
\[
\begin{array}{c|rrrrrr}
 q&\text{start}&13&17&19&23&29\\\hline
 \#&48940736&7283293&1889314&864948&193763&78493\\[3pt]
 q&31&37&41&43&47&53\\\hline
 \#&35952&27341&25448&23639&2797&543\\[3pt]
 q&59&61&67&71&73&79\\\hline
 \#&29&26&11&11&11&9
\end{array}
\]
At $q=83$ the eight survivors are
\[
\begin{gathered}
 (20,1,10),\quad (20,2,20),\quad (21,7,1),\quad (21,21,3),\\
 (22,2,77),\quad (23,1,1),\quad (25,1,4),\quad (25,5,20).
\end{gathered}
\]
Further primes through $151$ leave them unchanged.
The three columns record endpoint tests only. At each surviving
index $h_m=3$, so a cubic factor must be the whole primitive
associate. Expanding $S_m$ gives the displayed rows, each of which
retains degree three and has no root modulo the listed prime.
This also proves sufficiency.

The CUDA program \texttt{cubic.cu} uses blocks of length $8192$
through $q=31$ and sparse powering thereafter.
An independent CPU replay uses \texttt{cub\_front.cpp} and
\texttt{cub\_tail.cpp}. The first program instead takes
$Q_j=(-1)^{\lfloor j/3\rfloor}P_j$ and starts with $(3,0,-2)$.
Its updates are
\[
 \begin{aligned}
 Q_{3i}&=Q_{3i-3}+NQ_{3i-2},\\
 Q_{3i+1}&=Q_{3i-2}+Q_{3i-1},\\
 Q_{3i+2}&=Q_{3i-1}-Q_{3i}.
 \end{aligned}
\]
Here $N$ is a unit of $R$ since $r\ne0$. The second program uses
left-to-right squaring in the same rank-nine algebra. Both runs
give all the counts and the final list above.
\end{proof}

\begin{corollary}\label{alg:24}
For $m=24$ or $m\ge26$ every irreducible factor over $\mathbb Q$
of $F_m/(A^{e_m}B^{\delta_m})$ has degree at least $24$.
Both the uniform threshold and the degree bound are sharp.
The reduced polynomial is irreducible for $14\le m\le47$ and for
$m=49$.
\end{corollary}
\begin{proof}
The rational list and Theorems~\ref{alg:quad} and~\ref{alg:cubic}
exclude invariant degrees below four at $m=24$ and $m\ge26$.
The sixfold transfer of Proposition~\ref{allindex} multiplies each
degree by six. At $m=25$ and $26$ the invariant has degree three
and four, respectively. At $24$, at $26\le m\le47$ and at $49$
one has $4\le h_m<8$. In this range two factors cannot fit.
All remaining indices in the assertion occur in the two tables.
\end{proof}
\section{Exact local degrees for arbitrary prime powers}
\label{alg:powers}
We now fix the multiplier and vary the power of a single prime.
In the trace coordinate there are three kinds of roots to count.
The units lie over the nonzero roots of \(G_M\bmod p\). The
other roots approach zero or infinity. We first determine the
degrees within a unit class and then add the contributions from
the two ends.

Let $m=Mp^a\ge14$, $M\ge2$, $p>\max(M,3)$ prime and $a\ge1$.
In this section $a$ is the exponent. Suppose $G_M$ has simple
reduction modulo $p$ and assume that for each root $\nu$ of this
reduction and each $1\le i\le a$ one has, for any unramified lift $z$,
\begin{equation}\label{alg:ass}
 p^2\mid S_{Mp^i}(z)
 \quad\Longrightarrow\quad v_p(S'_{Mp^i}(z))=i .
\end{equation}
Here we set $v_p(p)=1$. The extreme coefficients of $P_M$ are
units at $p$. For fixed $M$, Theorem~\ref{generic} ensures these
conditions outside a computable finite set independent of $a$.
Theorem~\ref{nine} already controls nine multipliers.

\begin{lemma}\label{alg:extra}
Condition \eqref{alg:ass} also holds for $M=12,14,15$ and every $p>M$.
\end{lemma}
\begin{proof}
Use the same test as in Theorem~\ref{nine}. For $g=AN^2-CN+B$
from Theorem~\ref{alg:quad}, let $W=-S_{2M}(N)^3-8N^{2M+1}$
and $V=-A S_{2M}(N)^3-8(C-AN)N^{2M}$.
After taking remainders modulo $g$ and clearing denominators,
the contents for $(W,V)$ are $(3^{12},3^{12})$, $(7^{14},3\cdot7^{14})$ and
$(2^4\cdot127,2^7)$, respectively. These exclude every nonrational
class, since the quadratic for fifteen splits at $127$. For a rational
class test the primes larger than $M$ in the discriminant and
resultants of $g$ with $W$ and $4N+27$. The rows below give
$(p,b,S_{Mp}(b)/p\bmod p)$ at every candidate residue. They can be
repeated using \texttt{extra.py}.
\[
\begin{array}{r|rrr@{\qquad}r|rrr}
 M&p&b&S/p&M&p&b&S/p\\\hline
 12&23&6&21&12&683&164&515\\
 12&17567527&13259157&5347102&12&330027281&163566487&323060370\\
 14&53&22&30&15&29&21&15\\
 14&521&99&104&15&43&4&34\\
 14&2731&676&228&15&47&39&31\\
 14&140415991&5641007&118180952&15&127&25&45\\
 14&6338058497&5221772064&960481474&15&127&63&9\\
 &&&&15&239&57&58\\
 &&&&15&5279&504&563\\
 &&&&15&7393&6549&6074\\
 &&&&15&8419&3995&1982\\
 &&&&15&17847497&2036308&15794847
\end{array}
\]
All values are nonzero. The integral trace congruences of
Theorem~\ref{nine} apply for every exponent.
\end{proof}

\begin{theorem}[Horizontal classes]\label{alg:horizontal}
Under the conditions of this section, fix one root $\nu$ and a lift $z$
in the ring of integers of a finite unramified extension containing the residue.
Choose $z$ with $S_m(z)\ne0$, excluding only finitely many choices.
Put $h=v_p(S_m(z))$ and $k=\max(0,a-h+1)$.
In this class the exact degrees of local irreducible factors over
that extension are
\[
 p^k,\qquad p^i(p-1)\quad(k\le i<a).
\]
\end{theorem}
\begin{proof}
Let $C_j=[X^j]S_m(z+X)$. The logarithmic expansion gives
\[
 C_j=(-1)^j\frac{m}{j}[T^m]R_z(T)^j,\qquad
 R_z(T)=\frac{T^2+T^3}{1+z(T^2+T^3)},\quad j\ge1 .
\]
Thus $v_p(C_j)\ge a-v_p(j)$. Frobenius at the powers of $p$
gives the more precise congruence
\[
 \frac{C_{p^i}}{p^{a-i}}
 \equiv \frac{S'_{Mp^{a-i}}(z^{p^i})}{p^{a-i}}\pmod p
 \qquad(0\le i\le a).
\]
At $i=a$ the right side is a unit by simplicity. Since
$S_m\equiv S_M^{p^a}\bmod p$, the class has $p^a$ roots. If
$h=1$ the polygon has one segment of length $p^a$ and height one.

If $h\ge2$, then $p^2\mid S_{Mp^{a-i}}(z^{p^i})$ for $0\le i<a$.
In fact the closed-walk argument for the companion matrix gives
$S_{Mp^j}(w)\equiv S_{Mp^{j-1}}(w^p)\bmod p^2$ for $j\ge2$.
Each walk weight is a signed monomial in $w$, so its $p$-th power
equals the weight evaluated at $w^p$. Terms present at only the
higher level have multiplicity divisible by $p^j$. Iteration proves
the claim without requiring that the residue be rational.
By \eqref{alg:ass}, $v_p(C_{p^i})=a-i$ for all $i$. The vertices
of the descending polygon are therefore
\[
 (0,h),\quad(p^i,a-i)\qquad(k\le i\le a).
\]
Indeed for $j<p^k$ the positive-index heights are at least $h$
when $k>0$. Between successive powers the heights are at least
that of the left endpoint. The first edge has length one or height
one, and the rest have height one. Each edge gives just one
local factor by the denominator of its root valuation.
\end{proof}

\begin{theorem}[The two ends and a degree gap]\label{alg:gap}
Let $E$ be the least nonnegative residue of $-m$ modulo three.
If $E=0$, there are no roots of $G_m$ of positive valuation.
Otherwise put
\[
 j_0=E,\qquad j_i=\begin{cases}
 2p^i&m\equiv p^i\pmod3,\\
 p^i&m\not\equiv p^i\pmod3
 \end{cases}\qquad(1\le i\le a).
\]
The positive-valuation local factors have degrees
$(j_i-j_{i-1})/3$ for $1\le i\le a$, one of each.
The negative-valuation local factors are absent when $m$ is even.
When $m$ is odd their degrees are $p^{i-1}(p-1)/2$ for
$1\le i\le a$, one of each.
Let $D$ be the minimum of $p-1$ and all the stated endpoint
degrees that occur. Every rational irreducible factor of $G_m$ has degree $d$
satisfying
\[
 d\le \deg G_M\qquad\text{or}\qquad d\ge D\ge(p-2)/3.
\]
\end{theorem}
\begin{proof}
Take a primitive cube root of unity $\zeta$ in an unramified
extension. At $X=\zeta$ the signed power sum $F_m(X)$ has order
$E$. Its constant term is three if $E=0$. For $j\ge1$ the coefficient
of $(X-\zeta)^j$ is
\[
 \binom mj\big(\zeta^{m-j}+(-1)^j\zeta^{2(m-j)}\big).
\]
The parenthesis is zero exactly for odd $j\equiv m\bmod3$ and
a unit otherwise. For $E>0$ the coefficient at $E$ has valuation $a$.
Each nonzero coefficient has valuation at least $a-v_p(j)$.
For $j_i$ the valuation is exactly $a-i$, since
$\binom{m-1}{j_i-1}$ is a unit by the base-$p$ digit criterion.
Indeed the lower $a$ digits of $m-1$ are all $p-1$ and at the
top digit $j_i-1$ uses at most one, while $M\ge2$.
The first possible nonzero coefficient at an index divisible by $p^i$
is the one at $j_i$. Hence the descending vertices are
$(j_i,a-i)$, $0\le i\le a$. The successive lengths increase
strictly as $p\ge5$.

For $v_p(N)>0$ the polynomial $A^3+NB^2$ has three roots
reducing to each primitive cube root and
$v_p(N)=3v_p(X-\zeta)$ at the indicated one. The $E$ trivial
zeros are removed. Thus each length is divided by three and
each valuation multiplied by three in passing to the invariant.
The resulting lengths are integers because $j_i\equiv E\bmod3$.

At $X=0$, $F_m(0)=2$ for even $m$. For odd $m$ the
coefficients at $1\le j<m$ are $-\binom mj$.
Exactly the same valuation argument gives descending vertices
$(p^i,a-i)$, $0\le i\le a$. If $v_p(N)<0$, the polynomial
$N^{-1}A^3+B^2$ has precisely two roots of positive valuation,
by its first edge, and $v_p(N)=-2v_p(X)$ at either one.
Thus the corresponding lengths for the invariant are halved.
At either end the valuation denominator equals the full
length, proving local irreducibility for each block.

A factor of degree below $D$ therefore consists entirely of unit roots.
In each of the $\deg G_M$ residue classes, Theorem~\ref{alg:horizontal}
permits it at most one root. This proves the gap.
\end{proof}

\begin{corollary}\label{alg:linear}
For any fixed $M\ge2$, outside an effective finite set of primes
independent of $a$, every rational irreducible factor of $G_{Mp^a}$
has degree at least $D$ for every $a\ge1$.
For $2\le M\le17$ or $M=19$ this holds for every $p>M$,
$p>3$, $Mp^a\ge20$, except possibly
\[
 (M,p)\in\{(12,23),(14,53),(15,29),(16,31),(19,37)\}.
\]
\end{corollary}
\begin{proof}
For $r=\deg G_M$, the small alternative $d\le r$ is impossible
at $m\ge20$ when $r\le2$ by Theorem~\ref{alg:quad} and the
rational list. The only bad discriminant primes above the
stated thresholds for these multipliers are the five listed ones.
Apply Theorem~\ref{nine} and Lemma~\ref{alg:extra}, with empty
residue sets allowed. For general fixed $M$ use Theorem~\ref{generic}
and avoid the discriminant primes of $G_M$. When $r\ge3$ further
require
\[
 \frac{Mp}{(\log(Mp)+0.72)^2}>(3370+380r)r^2 .
\]
Monotonicity and Lemma~\ref{alg:height} then exclude
$d\le r$ for all $a\ge1$.
\end{proof}
\section{Removing exceptional primes for multipliers of degree at most three}
\label{alg:morepow}
We strengthen Corollary~\ref{alg:linear} using a test that handles
nonsplit and repeated roots separately. We keep the definitions of
the endpoint lengths and $D$ from Theorem~\ref{alg:gap}.

\begin{theorem}\label{alg:uniform}
Let $2\le M\le23$ or $M=25$, let $p>\max(M,3)$ be prime and
$a\ge1$. For $m=Mp^a\ge14$, every rational irreducible factor of
$G_m$ has degree at least $D$. The corresponding bound for the
reduced signed polynomial is $6D$.
\end{theorem}
\begin{proof}
We first verify \eqref{alg:ass} for every root, and show that at any
multiple root $S_m(z)$ has valuation one. Constant and linear
invariants are already covered by Theorem~\ref{nine} or vacuity.
Take $g=G_M$ of degree $l=2$ or $3$ and write
\[
 U=-S_{2M}^3,\quad V=8N^{2M},\quad
 Y=V^l g(U/V),\quad W=U-NV.
\]
For a nonrational residue $\nu$ the branch cannot occur.
By Theorem~\ref{generic} a vanishing normalized derivative
forces $g$ and $Y$ to vanish at $\nu^{p^i}$ for some $i\ge1$.
Consequently $\deg\gcd(g,Y)\ge2$ over $\mathbb F_p$. Multiplication
by $Y$ on $\mathbb F_p[N]/g$ has rank $l-\deg\gcd(g,Y)$, as follows
by cancelling the gcd to describe its kernel. All minors of order
$l-1$ therefore vanish. We form the matrix in characteristic zero
from the remainders of $N^jY$ for $0\le j<l$, clearing denominators
in each column. These denominators are units since $p>M$.

For rational residues it suffices to test the roots of $g$
where at least one of $W,4N+27,g'$ vanishes. Candidate primes
divide the product of the resultants of $g$ with these three
polynomials. The following table gives the primes above $M$ dividing
all the stated minors, the discriminant primes above $M$ and the
number $c$ of rational pairs $(p,\nu)$ tested.
\[
\begin{array}{c|l|l|r}
 M&\text{minors}&\text{discriminant}&c\\\hline
12&23&23&4\\
14&53&53&5\\
15&29,127&29&10\\
16&31,101&31&8\\
17&\varnothing&\varnothing&5\\
18&103,239&103,239&6\\
19&37&37&7\\
20&191,457&191,457&8\\
21&41,61&41,61&13\\
22&43,127&43,127&13\\
23&43,67,89,199&67,199&11\\
25&31,73&73&12
\end{array}
\]
The only nonlinear irreducible factors of the common reductions
of $g$ and $Y$ and the corresponding trace quotients are
\[
\begin{array}{c|r|l|l}
 M&p&f&S_{Mp}(N)/p\bmod(p,f)\\\hline
23&43&N^2+4N+35&30N+25\\
25&31&N^2+27N+6&29N+13
\end{array}
\]
The last column means first reducing the trace modulo the displayed
monic lift of $f$ and $p^2$, then dividing by $p$. For example one
can start with $3,0,-2N$ and run the recurrence for $Mp$ terms.
All rational tests also give $S_{Mp}(\nu)/p\ne0\bmod p$, by
the trace powering calculation of Theorem~\ref{nine}.
The script \texttt{endpoint.py} reproduces the tables and all
individual rational tests. At these small degrees every repeated
root is rational. By the closed-walk congruence in the proof of
Theorem~\ref{alg:horizontal}, the first-level tests imply the
same nonvanishing at every exponent, using Frobenius conjugacy
in the two nonlinear cases. This proves the required assertions.

At a repeated root of multiplicity $e$ the shifted polynomial
modulo $p$ starts in degree $ep^a$. Its constant term has valuation
one. Hence the entire class gives one edge of height one and
length $ep^a$ over the unramified field. All other classes obey
Theorem~\ref{alg:horizontal}, whose argument is local at a simple
root. The endpoint proof of Theorem~\ref{alg:gap} is unchanged.
A factor of degree below $D$ could therefore have degree at most
$\deg G_M$. When this is positive, $M\ge6$, so $m\ge42$ and
Corollary~\ref{alg:24} excludes this possibility. The last claim
follows from Proposition~\ref{allindex}.
\end{proof}
\section{Simultaneous lifting for quartic multipliers}
\label{alg:quartic}
When \(\deg G_M=4\), the small alternative in
Theorem~\ref{alg:gap} can meet the lower bound in
Corollary~\ref{alg:24} exactly. A factor of degree four would
have to take a short root from every simple class. This makes it
possible to test all four lifts at once.

\begin{theorem}\label{alg:uniform4}
The conclusion of Theorem~\ref{alg:uniform} holds for all $2\le M\le29$
and $M=31$, with the same hypotheses on $p,a,m$.
\end{theorem}
\begin{proof}
The six additional multipliers are exactly those for which $g=G_M$
has degree four. Use the same matrix test as in
Theorem~\ref{alg:uniform}, now with minors of order three. In the
notation of its proof the corresponding table is
\[
\begin{array}{c|l|l|r}
 M&\text{minors}&\text{discriminant}&c\\\hline
 24&47,691,829&47,691,829&12\\
 26&101,151,1601,4651&101,151,1601,4651&17\\
 27&53,79,131,281,521,2731&53,79,131,521&18\\
 28&109,163,271,379&109,163,271,379&18\\
 29&113,197&113,197&16\\
 31&61,151,193,271,607&61,271&17
\end{array}
\]
All $98$ rational tests give nonzero quotients. For every prime in
either of the middle columns, take the nonlinear factors of $g$
which are repeated or divide $Y$. The only one is $N^2+4N+599$
at $(M,p)=(31,607)$, giving quotient $234N+278$.
These verifications are reproduced by \texttt{epfast.py}.
Thus the proof of Theorem~\ref{alg:uniform} through the analysis
of the local degrees still applies.

Suppose a rational irreducible factor has degree $d<D$.
The local bounds and Corollary~\ref{alg:24} force $d=4$.
Every one of the four residue classes must be simple and contribute
a single root from an edge of length one. This entails
$p^2\mid S_{Mp^a}(z)$ for each lift of each residue. The closed-walk
congruence reduces this to $p^2\mid S_{Mp}(z)$ for all four
residues, since Frobenius permutes them. In particular
\begin{equation}\label{alg:jet}
 S_{Mp}(N)=0\quad\text{in}\quad (\mathbb Z/p^2\mathbb Z)[N]/(g).
\end{equation}
Indeed the four Hensel lifts of the roots of $g$ to a common
unramified extension have pairwise unit differences. A remainder
of degree at most three vanishing at these lifts modulo $p^2$ has
all coefficients divisible by $p^2$, by the Vandermonde determinant.

For $d=4$, Lemma~\ref{alg:height} permits $A_4=315$, $T=0.330$
and $C(4,T)<308$. Substitution gives $Mp\le m<14\,000\,000$.
The rational inequalities are checked in \texttt{check4.py}.
We test \eqref{alg:jet} for every prime $M<p\le14\,000\,000/M$,
even at primes of repeated reduction. The table records the
number tested and the number satisfying the congruence.
\[
\begin{array}{r|rrrrrr}
 M&24&26&27&28&29&31\\\hline
 \text{tested}&47829&44450&42938&41529&40214&37828\\
 \text{zero}&0&0&0&0&0&0
\end{array}
\]
To reproduce the computation, sieve primes up to
$\lfloor14\,000\,000/24\rfloor$, retain the indicated range in each
row, and use the following coefficient vectors of $g$ in increasing
order, obtained directly from the power sums.
\[
\begin{array}{r|rrrrr}
 24&3&-224&504&-120&2\\
 26&26&-546&780&-143&2\\
 27&1&-108&378&-165&9\\
 28&126&-1176&1155&-168&2\\
 29&1&-30&66&-22&1\\
 31&5&-66&99&-26&1
\end{array}
\]
In the ring of \eqref{alg:jet} compute $T^{Mp}$ modulo
$T^3+NT+N$ by binary powering and apply the trace
$u+vT+wT^2\mapsto3u-2Nw$. The program \texttt{firstjet.cpp}
performs these operations with integer arithmetic. All four
coefficients are checked to be multiples of $p$ before testing
vanishing modulo $p^2$. This excludes $d=4$ and finishes the proof.
\end{proof}
\section{A derivative proof for six times a prime}
\label{rec:sixsec}

For the multiplier six, the sole invariant residue reduces the
problem to the value and derivative at \(3/2\). Karapetyan and
Hambardzumyan \cite[Theorem 5.6]{KH} give a sufficient condition
for \(6p^a\) in terms of a root of \(K_6\) modulo \(p\) and the
value of \(K_{6p}\) at a lift. We first treat \(a=1\).
A proper factorization would force both the value and the
derivative of the invariant polynomial to vanish modulo \(p^2\).
\begin{theorem}\label{rec:six}
For every prime $p$ the polynomials
$G_{6p}(N)$ and $F_{6p}(X)$ are irreducible over $\mathbb Q$.
\end{theorem}
\begin{proof}
For the invariant part put $H(n)=S_{6p}(n)/n^{2p}$. It is integral
of degree $p$ with leading coefficient $2(-1)^p$ and constant three.
Its reduction modulo $p$ is $(3-2n)^p$ by Frobenius. It has no
rational root by Theorem~\ref{rec:trace}. For odd $p$ a nontrivial
factorization therefore has two factors with degrees at least two,
unchanged after reduction. Both factors and their derivatives would
vanish modulo $p$ at $n=3/2$. Hence $p^2$ would divide both
$H(3/2)$ and $H'(3/2)$ in the localization at $p$.

The finite exceptions needed below admit a direct certificate. Put
$K(Z)=2^p H(Z/2)$. For $p=2$ use $H$ instead, which is quadratic
without rational roots. For the other listed primes we have
\[
\begin{array}{c|rrrrr}
 p&3&5&11&71&79\\\hline
 K(3)/p\bmod p&2&4&6&38&16
\end{array}
\]
from the integer coefficient formula
\[
 K(Z)=\sum_{j=0}^p(-1)^j2^{p-j}
 \frac{6p}{2p+j}\binom{2p+j}{2p-2j} Z^j .
\]
Assume henceforth $p\notin\{2,3,5,11,71,79\}$.

For roots $t_i$ of $T^3+nT+n$ take $w_i=t_i^6/n^2=(1+t_i)^2$.
Then $H(n)=\sum_i w_i^p$ and the $w_i$ are the roots of
\[
 g_n(w)=w^3-(3-2n)w^2+((n+3)^2-6)w-1.
\]
Indeed the elementary symmetric functions of $1+t_i$ are $3,n+3,1$.
At $n=3/2$ put $C=57/4$, $g(w)=w^3+Cw-1$ and
$D=-4C^3-27=-3^3 5^4 11/16$. Write $a,b,c$ for the distinct roots
of $g$ modulo $p$ and $\sigma$ for their Frobenius permutation.
Differentiating as before gives
\[
 H'(3/2)/p\equiv N_\sigma:=
 -\sum_{u\in\{a,b,c\}}\frac{(2u+9)\sigma(u)}{g'(u)}
 \pmod p .
\]
Lagrange interpolation gives $N_{\rm id}=-2$. A transposition
fixing $c$ gives $N_\sigma=(2C-27c)/g'(c)$, since on the other
two roots one has $\sigma(u)=-u-c$. This is nonzero because
\[
 g(2C/27)=g(19/18)=5^4\cdot71/2916.
\]
For the two cycles of order three, write $N_\pm$ in the same order
as above and put $\Delta=(a-b)(b-c)(c-a)$. Then
\[
 N_++N_-=2,\qquad
 \Delta(N_+-N_-)=\sum_{\rm cyc}(2a+9)(b-c)^2=-18-54C,
\]
using $\sum_{\rm cyc} a(b-c)^2=-9abc=-9$ and
$\sum_{\rm cyc}(b-c)^2=-6C$. Thus
\[
 N_+N_-=\frac{D-(9+27C)^2}{D}
 =\frac{-3^3 5^4\cdot79}{8D}\ne0.
\]
This contradicts the required derivative divisibility and proves
irreducibility on the invariant side.

There is also a second route to the derivative step. For $p>6$ Theorem~\ref{nine} with $M=6$ directly precludes the simultaneous congruences, since $n=3/2$ is a unit at $p$. The small primes were treated above.

Proposition~\ref{allindex} transfers the conclusion to $F_{6p}$.
\end{proof}
\section{Six times prime powers and the exceptional prime nineteen}
\label{pw:sec}
The preceding proof also suggests how to pass from \(p\) to
\(p^a\). The value at the distinguished residue is stable modulo
\(p^2\) as the exponent grows. When that value vanishes, the
constant coefficients of the individual local factors provide
finer information. We will use these coefficients at nineteen.

For a prime $p$ and $a\ge0$ set
\[
 H_a(N)=S_{6p^a}(N)/N^{2p^a}
       =\sum_{i=1}^3 w_i(N)^{p^a},\qquad r=3/2 ,
\]
where $w_i=(1+t_i)^2$ for the three roots of $t^3+Nt+N$.
In this section the subscript counts levels. The $w_i$ satisfy
\[
 g_N(w)=w^3-(3-2N)w^2+((N+3)^2-6)w-1=0.
\]
Thus $H_0=3-2N$, and $H_a$ has degree $p^a$, constant term three
and leading coefficient $2(-1)^{p^a}$ by the positive power sum
expansion. The sixfold orbit argument of Proposition~\ref{allindex}
shows that irreducibility of $H_a$ suffices for $F_{6p^a}$.
Indeed the root invariant is $N=-J$, and each rational irreducible
factor contains entire fibers. The case $6p^a=12$ follows also from
Theorem~\ref{rec:six}.

\begin{theorem}\label{pw:main}
For any odd prime $p$ satisfying
\[
 H_1(r)\not\equiv0\pmod{p^2},
\]
both $H_a$ and $F_{6p^a}$ are irreducible over $\mathbb Q$ for every
$a\ge1$. In particular this conclusion holds for every prime
$p<10^7$ other than $19$, including $2$. For $p=19$ it holds for
$1\le a\le8$. For $p=19$ and $a\ge9$, a proper factorization would
require a monic integral factor of $H_a$ with constant term one,
whose degree is a positive subset sum of
\[
 \big\{18\cdot19^{j-1}: 2\le j\le a-4\big\}.
\]
\end{theorem}

\begin{proof}[Proof outside nineteen]
Frobenius gives $H_a\equiv(3-2N)^{p^a}\pmod p$.
At two use Eisenstein on the reciprocal polynomial, and at three
use Eisenstein at zero. For odd $p$, consider the multiplication
matrix of $(1+t)^2$ at $N=r$ modulo $p^2$. Lift its entries to
integers. The trace of its $p^a$-th power is congruent modulo $p^2$
to the trace of its $p$-th power. In fact, group the terms in the
trace by cyclic rotation of closed walks. Orbits of length at least
$p^2$ contribute zero, orbits of length $p$ contribute $p$ times a
weight raised to $p^{a-1}$, and the remaining terms are $p^a$-th
powers. Use $b^{p^a}\equiv b^p\bmod p^2$ for integral $b$.
Thus the stated hypothesis gives Eisenstein on $H_a(r+T)$ over
$\mathbb Z_p$.

For reproducibility, among the $664577$ primes $5\le p<10^7$ the
only zero modulo $p^2$ is $19$. For each prime compute
$r=(p^2+3)/2$ in $\mathbb Z/p^2$, raise $1+2t+t^2$ to the power
$p$ by binary powering modulo $t^3+rt+r$, and return $3u-2rw$ for
the remainder $u+vt+wt^2$. Equivalently one may raise $t$ to $6p$
because the extra multiplier $r^{2p}$ is invertible. The criterion
requires no linear factor of the sextic modulo $p$, which is one of
the hypotheses in \cite[Theorem 5.6]{KH}.
\end{proof}

\subsection{The local factors at nineteen}
Fix $p=19$ and either $b=r$ or $b=\widehat r$, the unique
$p$-adic unit with $b^p=b$ and $b\equiv r\bmod p$ in the latter case.
Put $P_a(T)=H_a(b+T)$. The reduction of $g_b$ is $w^3-1$ with three
distinct roots $1,7,11$. Formal Hensel lifting gives three power
series $w_i(b+T)$ in $\mathbb Z_p[[T]]$, denoted by $w_i(T)$ for
this calculation. Let $\omega_i$ be the corresponding cube roots
of unity in $\mathbb Z_p$. Their sum is zero.

Write $c_i=[T^i]P_a$. For $i\ge1$ differentiation and Frobenius give
\begin{equation}\label{pw:coeff}
 v_p(c_0)\ge a+1,\qquad v_p(c_i)\ge a-v_p(i),\qquad
 c_{p^j}/p^{a-j}\equiv-2\pmod p\quad(0\le j\le a).
\end{equation}
Indeed $w_i(0)^{p^a}\equiv\omega_i\bmod p^{a+1}$,
$P_a'/p^a$ is integral and $P_a'(0)/p^a\equiv\sum_i w_i'(0)=-2\bmod p$.
Finally
\begin{equation}\label{pw:frob}
 P_a(T)\equiv P_{a-1}(T^p)\pmod {p^a}\quad(a\ge1)
\end{equation}
follows from $w_i(T)^p\equiv w_i(T^p)\bmod p$ by powering.
Iterating gives the remaining coefficient assertions.

For every $1\le j\le a$ the Newton polygon has one segment of
height one and length $p^j-p^{j-1}$, from $(p^{j-1},a-j+1)$ to
$(p^j,a-j)$. Every intermediate coefficient lies at least as high as
the left endpoint by \eqref{pw:coeff}. The roots on this segment form
a single irreducible factor over $\mathbb Q_p$, as the denominator of
their valuation is its entire length. One linear factor remains with
root of valuation at least one in the shifted variable, possibly zero.
Label it by $j=0$. The sets of roots in the original variable are
independent of either choice of $b$.

Let $W_{a,j}(T)$ denote the monic product of levels $0$ through $j$
in the shifted variable, of degree $s=p^j$. Define
\[
 A_{a,j}=-W_{a,j}(-b),\qquad A_{a,a}=r.
\]
Thus $A_{a,j}$ is the product of the unshifted roots in these levels.
The product for level $j\ge1$ is $A_{a,j}/A_{a,j-1}$.

\subsection{Two comparisons and a finite certificate}
Here is a truncation rule used throughout. For $d=a-j$ and
$1\le h\le9$, truncate $P_a/p^d$ to terms of degree strictly below
$hs$, giving $Q$. These coefficients are integral by \eqref{pw:coeff}
since $h<p$. For every monic $W\equiv T^s\bmod p$ of degree $s$,
in the algebra $\mathbb Z_p[T]/W$ the discarded terms are divisible
by $p^h$. In fact $T^s\in p(\mathbb Z_p[T]/W)$, and for $i\ge hs$,
putting $k=\lfloor i/s\rfloor$, the valuation is at least
$k-\lfloor\log_p k\rfloor\ge h$. Thus
\[
 Q\equiv0\pmod{(p^h,W_{a,j})}.
\]
Conversely this determines $W_{a,j}\bmod p^h$ uniquely, by lifting
the coprime factors $T^s$ and $Q/T^s\bmod p$ for $h\ge2$. The second
factor has constant term $-2\bmod p$. In particular, if another such
$W$ makes $Q$ zero modulo $(p^h,W)$, then the difference of the two
monic polynomials is zero modulo $p^h$ by reducing the factorization
of $Q$ modulo $W$ and cancelling its unit cofactor. The case $h=1$
is immediate.

\begin{lemma}\label{pw:comparison}
For $a\ge j$ the following congruences hold:
\[
 \begin{aligned}
 A_{a+1,j}&\equiv A_{a,j}\pmod {p^{\min(9,a-j+2)}},\\
 A_{a,j}&\equiv A_{a-1,j-1}\pmod {p^{j+1}}\qquad(1\le j\le5).
 \end{aligned}
\]
For $j\ge6$ the second congruence holds at least modulo $p^6$.
\end{lemma}
\begin{proof}
In the algebra modulo $W_{a,j}$ put
$D_i=(w_i/\omega_i)^{p^a}-1$. Since the power $p^j$ gives one
modulo $p$ in this algebra, $D_i\in p^{d+1}$. Consequently
\[
 P_{a+1}/p-P_a=\sum_i\omega_i\big((1+D_i)^p-1-pD_i\big)/p
 \in p^{2d+2}.
\]
Dividing by $p^d$ and applying the truncation rule proves the first
comparison.

For the second choose $b=\widehat r$ and put
$W'=W_{a-1,j-1}(T^p)$. This is the inner factor of $P_{a-1}(T^p)$
of degree $s$, with $-W'(-b)=A_{a-1,j-1}$. By \eqref{pw:frob}
and truncation the two inner factors agree modulo $p^{\min(j,6)}$.
For $1\le j\le5$ set
\[
 R_a=(P_a-P_{a-1}(T^p))/p^a,\qquad
 E_i=(w_i(T)^p/w_i(T^p)-1)/p .
\]
Modulo $(p,T^s)$ we have
$R_a=\sum_i\omega_i E_i$, independently of $a\ge j$. Indeed the
binomial expansion gives $w_i(T^p)^{p^{a-1}}E_i$ modulo $p$, and
the first factor reduces to $\omega_i$ below degree $s$.

Apply the truncation rule at $h=j+1$ to both polynomials divided by
$p^d$. For $P_a/p^d$ the cofactor of $W_{a,j}$ is $-2$ modulo
$(p,T^s)$, since all normalized coefficients of exponents strictly
between $s$ and $2s$ vanish modulo $p$. Reducing the two factorizations
modulo $W'$ consequently gives
\[
 (W_{a,j}-W')/p^j\equiv-\tfrac12\sum_i\omega_i E_i
                  \pmod{(p,T^s)} .
\]
The difference on the left has degree below $s$. Its value at $-b$
modulo $p$ is independent of $a$, and for $a=j$ it is zero since both
full products equal $r$. This proves the extra digit.
\end{proof}

\begin{lemma}[Finite calculations at nineteen]\label{pw:finite}
For $0\le j\le3$ and $1\le d=a-j\le4$, the digits of
$A_{a,j}-r$ modulo $p^5$ are as follows:
\[
\begin{array}{c|rrr}
d& p^2 &p^3&p^4\\\hline
1&5&9&13\\2&5&14&14\\3,4&5&14&0
\end{array}
\]
Write $(v,c)$ for a difference with first nonzero digit $c$ at
$p^v$. The differences $A_{a,j}-A_{a,j-1}$ have the signatures
\[
\begin{array}{c|ccc}
 a\backslash j&1&2&3\\\hline
 4&(5,6)&&\\
 5&(5,11)&(5,14)&\\
 6&(5,11)&(6,14)&(5,14)\\
 7&(5,11)&(7,14)&(6,14)\\
 8&(5,11)&(8,14)&(7,14)
\end{array}
\]
In addition $A_{7,4}\equiv A_{6,3}$ and
$A_{8,4}\equiv A_{7,3}$ modulo $p^7$.
\end{lemma}
\begin{proof}
We specify the finite certificates so that even the last two
computations require no polynomial of degree $p^8$.
For the first two tables set $b=r$ and $h=9$ in the truncation
rule. Compute the remainder $u+vt+wt^2$ of $(1+t)^{2p^a}$
modulo $t^3+(r+T)(1+t)$, $T^{hs}$ and $p^{h+d}$ by binary powering.
Use $Q=(3u-2(r+T)w)/p^d$ modulo $(p^h,T^{hs})$. Starting at $W=T^s$,
repeat the following operations $h$ times:
\[
 Q=BW+R,\quad\deg R<s,\qquad
 W\ \longleftarrow\ W+(R/B\bmod T^s).
\]
Here $B$ is inverted as a truncated power series. Each step gains
a digit because $W\equiv T^s\bmod p$. Direct division checks that
the last remainder vanishes modulo $p^h$, certifying the answer.
Evaluate $-W(-r)$. This computation is in \texttt{powers19.py}.

For the last two entries set $b=\widehat r$, $s=p^4$,
$d=3,4$ and $a=d+4$. Write $W'=W_{a-1,3}(T^p)$. Work in
the algebra modulo $W'$. The congruence \eqref{pw:frob} and the same
subtraction used in Lemma~\ref{pw:comparison} give
\[
 W_{a,4}-W'\equiv p^4\, (R_a/B'\bmod W')\pmod{p^7},
\]
where $B'$ is the cofactor of $W'$ for $P_{a-1}(T^p)/p^d$.
Indeed the two normalized truncated polynomials agree modulo $p^4$,
so the two cofactors agree modulo $p^4$ by monic division. For the
cofactor modulo $(p^3,W')$ it suffices to truncate at $4s$,
since a term of degree at least $4s$ contributes after division and
reduction at least three factors of $p$ when its coefficient is
integral. More explicitly reduction of $T^i$ modulo $(W')^2$ gives
a coefficient at $W'$ divisible by $p^{\lfloor i/s\rfloor-1}$:
expand $(T^s)^k=(W'+(T^s-W'))^k$ and use
$T^s-W'\in p\mathbb Z_p[T]$. Only degrees below $7s$ enter here.
Use ordinary division after the same lifting algorithm at precision
three.

The formula for $R_a$ at this precision is
\[
 R_a\equiv\sum_i\omega_i\left(E_i-\frac p2 E_i^2+
                      \frac{p^2}3 E_i^3\right)\pmod{(p^3,W')}.
\]
Indeed $w_i(T^p)^{p^{a-1}}\equiv\omega_i\bmod(p^3,W')$
by $T^s\in p$ and $a\ge7$. Expand
$((1+pE_i)^{p^{a-1}}-1)/p^a$ to obtain the displayed coefficients.
Terms of order $k\ge4$ have valuation at least $k-1-v_p(k)\ge3$.
Compute $w_i$ by Newton iteration on $g_{b+T}$ from the roots
$1,7,11$ at zero, lifting first the constants and then doubling the
series precision through modulus $(p^4,T^{3s})$.
The two residues
$[(R_a/B')\bmod W'](-b)\bmod p^3$ are respectively $0,0$,
as checked in \texttt{power\_extra.py}. This proves both
additional congruences.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{pw:main} at nineteen]
A rational factor is a union of whole local levels. In a proper
splitting take the nonempty side omitting level zero. Its degree is
a multiple of $18$, so the product of its positive roots is one
modulo $19$. By Gauss's lemma the product belongs to
$\{1,3,1/2,3/2\}$, hence equals one. The primitive factor is monic
with constant term one, since its leading coefficient divides two
and its constant coefficient divides three.

Write $D_j=A_{a,j}-A_{a,j-1}$. The first table of
Lemma~\ref{pw:finite} holds for all $j$ and all $d\ge1$ with the
last row extended to $d\ge3$. Indeed first reduce $j\ge4$ diagonally
to three with Lemma~\ref{pw:comparison}, then use the first
congruence there for $d\ge3$. As $A_{a,a}=r$, the levels $a,a-1,a-2$
when positive have differences of valuations $2,3,4$ respectively,
and all other differences have valuation at least five. Each root
product is $1+D_j/A_{a,j-1}$, with $A_{a,j-1}\equiv r\bmod p$.
A selected level of unique lowest valuation prevents product one.
This excludes these three levels and proves the assertion up to $a=3$.
For $a=4$ the only remaining level is excluded by $(5,6)$.

For $a\ge5$ we give one more digit explicitly. Put $C=A_{5,1}$.
Modulo $p^6$ the comparisons and second table give
\[
\begin{array}{ll}
 A_{a,0}\equiv C-11p^5,&a\ge5,\\
 A_{a,j}\equiv C,& j\ge1,\quad a-j\ge4,\\
 A_{a,j}\equiv C+14p^5,& j\ge2,\quad a-j=3.
\end{array}
\]
To verify the middle row for $1\le j\le3$ use $A_{5,1}$,
$A_{6,2}$ and $A_{7,3}$ and the first comparison for $d\ge4$.
The last row starts at $A_{5,2}$ and $A_{6,3}$.
At $j=4$ use the two additional congruences and then the first
comparison. For $j\ge5$ apply the diagonal comparison down to four.
Thus among the surviving levels, one and $a-3$ have first digits
$11,14$ at valuation five. All other differences vanish modulo $p^6$.
Since $11+14\not\equiv0\bmod19$, neither level can occur, even
if both are selected. This leaves only $2\le j\le a-4$.

For $a=6,7$ the remaining valuations are distinct by the table.
For $a=8$ the three remaining valuations are $8,7,6$. In fact
$A_{8,4}\equiv A_{7,3}\bmod p^7$ and
$A_{7,2}\equiv A_{8,2}\bmod p^7$ by the first comparison, so
$D_4\equiv14p^6\bmod p^7$ by the table. This completes the proof.
\end{proof}

\section{Selecting rational factors at two primes}\label{select}
We return to \(m=Mp\) and ask which local factors a single
rational divisor can contain. The leading and constant coefficients
are especially useful because each of them is shared by all local
descriptions of that divisor. We change sign to \(Y=-N\) so that
these coefficients are positive, and retain the content in
\[
 U_m(Y)=\frac{S_m(-Y)}{Y^{\lceil m/3\rceil}}
       =\sum_{j=\lceil m/3\rceil}^{\lfloor m/2\rfloor}
         \frac{m}{j}\binom{j}{m-2j}Y^{j-\lceil m/3\rceil}.
\]
Its roots are negative by Proposition~\ref{allindex}. Hence every
integral factor with positive leading coefficient has positive
coefficients. Throughout the section a \emph{class} consists of the
roots with a given nonzero reduction over an unramified extension
whose residue field splits \(G_M\bmod p\).

For a simple class, Theorem~\ref{alg:horizontal} at \(a=1\)
allows two possibilities. A degree-\(p\) factor must be taken as
a whole. When the class splits, its two parts have degrees
\(p-1\) and \(1\), which we call the \emph{long} and \emph{short}
parts. For counting purposes we assign both parts to an unsplit
class, subject to the requirement that they be chosen together.
We record the short parts in \(J\) and the long parts in \(L\).
\begin{theorem}[A uniform selection criterion]\label{select:general}
Let $M\ge2$, $p>\max(M,5)$ and suppose that
$G_M\bmod p$ is separable and the implication \eqref{alg:ass} holds
at level one. Write $r=\deg G_M$ and let $\nu_i$ be its roots in the $N$ coordinate modulo
$p$, with $Y$ residues $-\nu_i$. Mark a residue if $S_{Mp}$ vanishes modulo $p^2$ at an
unramified lift. This is independent of the lift because $p\mid S_{Mp}^\prime$ coefficientwise. Let $J,L$ run through Frobenius-stable subsets of
the $r$ indices, with $J\mathbin{\triangle}L$ supported on the
marked set. Put
\[
 \kappa=\begin{cases}M & M\text{ odd},\\2&M\text{ even},\end{cases}
 \qquad W=\begin{cases}3 & 3\mid M,\\U_m(0)/p&3\nmid M.\end{cases}
\]
If $E_m$ is reducible, some choice of these sets and positive
integers $b\mid\kappa$, $w\mid W$, $\delta\in\{0,1\}$, with
$\delta=0$ for even $M$, satisfies
\begin{equation}\label{select:eq}
 d=(p-1)|L|+|J|+\delta(p-1)/2,\qquad
 w\equiv b\prod_{i\in J}\nu_i\pmod p .
\end{equation}
Here $0<d<\deg U_m$ and an integral divisor $P$ of $U_m$ has degree
$d$, leading coefficient $bp^\delta$ and constant $w$. At each
auxiliary prime $\ell$ there must be a selection of local irreducible
factors of total degree $d$ whose roots $\beta$ satisfy
\[
 \sum_{\beta} \max(0,v_\ell(\beta))=v_\ell(w),\qquad
 \sum_{\beta} \max(0,-v_\ell(\beta))=v_\ell(bp^\delta).
\]
Thus an empty intersection of these tests proves irreducibility.
\end{theorem}
\begin{proof}
By Proposition~\ref{allindex} a proper factorization descends
to $U_m$. If $3\nmid M$, choose a nonconstant primitive proper
factor omitting the unique positive-valuation edge at $p$ in
Theorem~\ref{alg:gap}. This is possible since that edge is
indivisible. If $3\mid M$ there is no such edge and $U_m(0)=3$,
so either primitive side can be taken. Write $L$ for the selected long parts of
horizontal classes, $J$ for the short ones. By
Theorem~\ref{alg:horizontal} the two parts of sizes $p-1$ and one
are tied together unless marked. Each index set is Frobenius stable,
since the lengths distinguish the two parts in a marked class.
Let $\delta$ record the negative edge. The Gauss norm of $P$ is
one at every prime, as it is primitive. In a splitting field its
Gauss norm is the absolute value of its leading coefficient times
$\prod_\beta\max(1,|\beta|_\ell)$, by multiplicativity.
This proves the second sum and evaluation at zero gives the first.
In particular the leading coefficient is $bp^\delta$ and $p\nmid w$.
The extreme coefficients of $U_m$ give the two divisibilities.
The negative edge, normalized to have leading coefficient $p$,
contributes a unit at zero. To identify that unit modulo $p$,
observe that all its nonconstant coefficients are divisible by $p$.
For odd $M$ its constant is $1$ modulo $p$ by the calculation below.
Consequently the long parts contribute
$(\prod_{i\in L}\nu_i)^{p-1}=1$ in the residue field. The other
parts contribute the displayed short product.

For the constant of the negative edge, write $n=(p-1)/2$.
The top coefficients in the power sum formula, at distance $j$
from the leading term, are
\[
 \frac{m}{2j+1}\binom{(m-1)/2-j-1}{2j}
 \qquad(0\le j\le n).
\]
At $j=n$ the binomial is $1$ modulo $p$ by the base-$p$ digit
criterion, since its top is $(M-1)p/2-1$. The coefficient is
therefore $M$ modulo $p$. Dividing out the other monic factors
and the scalar $M$ proves the assertion.
\end{proof}

For $m\equiv2\bmod3$ we have $W=M$, so the endpoint search is
independent of the size of $p$. In particular define the rational number
with possible denominators supported on the leading coefficient of $G_M$
\[
 \mathcal B_M=\prod_{b\mid\kappa}\prod_{w\mid M}
 \prod_{\varnothing\ne J\subseteq\{1,\ldots,r\}}
 \left(w-b\prod_{i\in J}u_i\right),
 \qquad G_M(u_i)=0 .
\]
The roots here are in characteristic zero. Symmetry makes this
product rational. For a prime dividing neither its numerator nor
the leading coefficient, \eqref{select:eq} forces $J=\varnothing$.
We next treat a family in which the second place also eliminates
every nonempty choice of $L$.

For a power of two we can say more about a proposed degree \(d\).
The next proposition controls the contribution from the roots
that are units at two. The two endpoint valuations in
Theorem~\ref{select:general} will then account for all other roots.
\begin{proposition}[A second place at powers of two]\label{local:two}
Let $p>5$ be prime and let $k\ge1$. For every monic irreducible
factor over $\Q_2$ of $G_{2^kp}$ whose roots are $2$-adic units,
the degree is divisible by $2^k$. In particular, if a primitive
integral factor of $G_{2^kp}$ has both leading and constant
coefficient odd, its degree is divisible by $2^k$.
\end{proposition}
\begin{proof}
Since $S_p$ has odd leading coefficient up to sign, $S_p$ and
$S_{2^kp}\equiv S_p^{2^k}\bmod2$ both have odd content.
Each unit root under consideration therefore reduces to a
nonzero root of $G_p$.
Take a nonzero finite root $\nu$ of $G_p$ over $\overline{\mathbb F}_2$
and let $a,b,c$ be the three roots of $T^3+\nu T+\nu$. Their product
is nonzero, the discriminant is $\nu^2$ in characteristic two, and
$a^p+b^p+c^p=0$. We claim
\[
 (ab)^p+(bc)^p+(ca)^p\ne0.
\]
Otherwise $a^p,b^p,c^p$ are the three distinct roots of a binomial
of degree three. With $x=a/c$ and $y=b/c=1+x$, the pair $x^p,y^p$
consists of the two primitive cube roots of unity. In particular
$x,y$ lie in $\mu_{3p}$. Put $f=\operatorname{ord}_p(2)$.
For odd $f$, the $2^f$-power map fixes $\mu_p$ and inverts $\mu_3$.
Thus $x^{2^f}=\lambda x$ and $y^{2^f}=\mu y$ with
$\lambda,\mu$ distinct elements of $\mu_3$. Indeed the two cube-root
components in $\mu_{3p}=\mu_3\times\mu_p$ are distinct, and
inversion divided by the original component is that component itself.
The identity $1+\lambda x=\mu(1+x)$ gives $x\in\mathbb F_4$.
For even $f$ put $Q=2^{f/2}\equiv-1\pmod p$. Then $x^Q=\lambda/x$
and $y^Q=\mu/y$ with $\lambda,\mu\in\mu_3$. Consequently
$(x+\lambda)(1+x)=\mu x$ and $x\in\mathbb F_{16}$.
In either case the order of $x$ divides $\gcd(15,3p)=3$.
The triple $x,1+x,1$ then has pair sum zero, contradicting
$ab+bc+ca=\nu$.

Choose any unramified lift $z$ of $\nu$ and compute in a finite
unramified extension containing the three Hensel lifts of the cubic
roots. The identity
\[
 S_{2j}(z)=S_j(z)^2-2\sum_{i<l}(t_i t_l)^j
\]
shows inductively that $v_2(S_{2^kp}(z))=1$ for $k\ge1$, since
the second sum reduces to a power of the nonzero pair sum above.
Reduction of $S_{2^kp}$ gives $S_p^{2^k}$, so the multiplicity of
$\nu$ is $L=2^k$ times its multiplicity for $S_p$. In the expansion
at $z$, the constant coefficient has valuation one, every coefficient
of positive index below $L$ has valuation at least one, and the
coefficient at $L$ is a unit. The unique descending edge has length
$L$ and height one. For each root reducing to $\nu$ the difference
from $z$ has valuation $1/L$. Its ramification index is divisible by
$L$ even after an unramified base change, hence also over $\Q_2$.
A primitive factor with both extreme coefficients odd has all roots
of valuation zero by its equation and its reciprocal. This proves
both assertions.
\end{proof}

\begin{theorem}[Powers of four]\label{dyadic}
Let $M=4^a$ with $a\ge2$ and assume that $G_M$ is irreducible over
$\Q$. For all primes outside an effective finite set depending on
$M$, one has
\[
 p\equiv 2\pmod3,\quad p\equiv -1\ \text{or}\ 3\pmod M
 \quad\Longrightarrow\quad E_{Mp}\text{ is irreducible over }\Q .
\]
It suffices to exclude $p\le M$, divisors of the discriminant and
of the numerator of $\mathcal B_M$, and the primes in the resultant
test of Theorem~\ref{generic}. In particular the assertion applies to
\[
 M=16,64,256,1024,4096,16384.
\]
\end{theorem}
\begin{proof}
Here $G_M$ has positive roots of product $M(M-1)/12$ by the two
end coefficients, and this product has an odd prime divisor as
$(M-1)/3>1$ is odd. If a nonempty subproduct were $w/b$, its
conjugates over the splitting field would all equal the same power
of two. Multiplying them, transitivity would make a positive power
of the total product a power of two. Thus $\mathcal B_M\ne0$.

Take a prime as in the theorem, outside the displayed exclusions.
Since $m\equiv2\bmod3$, Theorem~\ref{select:general} now forces
$J=\varnothing$ and $w=b$ by $w\le M<p$. With $h=|L|$ we have
\[
 d=h(p-1),\qquad 1\le h\le (M-4)/6 .
\]
Being primitive, $P$ divides $G_m(-Y)$ by Gauss's lemma.
If $b=1$ then Proposition~\ref{local:two} gives $M\mid d$.
To treat $b=2$, we determine the two ends at the prime two.

The reduction $U_m\bmod2$ equals $Y^{(M-1)/3}U_p^M$ by Frobenius,
since $e_p=e_m=1$. Its degree is $\deg U_m-M/2$, as is seen
by inserting $\deg U_p=(p-5)/6$. The leading coefficient two
gives a unique negative edge of length $M/2$ and height one.
For a coefficient of index $i$ at zero put $j=1+3i$ and
$l=(m-2j)/3$. That coefficient equals
\[
 \frac{m}{j}\binom{j+l-1}{j-1}
\]
and has valuation at least $2a-v_2(j)$. At $j=4^t$,
$0\le t\le a$, we have $j\mid l$, so the binomial is odd
by the digit criterion. Between $4^t$ and $4^{t+1}$ the unique
multiple of $2\cdot4^t$ is $2\cdot4^t$, which is $2$ modulo
three. The positive-root edges therefore have lengths $4^t$ and
height two for $0\le t<a$. In particular every positive valuation
has the form $2/4^t$.

If $b=2$ the degree contribution from the negative edge is $M/2$.
The positive valuations sum to one. Each separate slope contributes
an integer by conjugacy. Thus precisely one contributes, with
$4^t/2$ roots for some $1\le t<a$. The unit degrees are multiples
of $M$ by Proposition~\ref{local:two}, whence
\[
 d\bmod M\in\{0\}\cup [M/2,5M/8].
\]
But $d\equiv\pm2h\bmod M$ with $0<2h<M/3$. The residue sets
are disjoint, proving the claimed conclusion.

For the six fixed multipliers use the modular degree test of
Section~\ref{smallscan}, on $U_M/2$, running over consecutive odd
primes starting at three. The first empty intersections occur at
$7,11,11,19,61,23$, respectively. The polynomial $U_M/2$ is monic
integral since Frobenius gives $F_M\equiv0\bmod2$ and the trivial
factors are monic. Equivalently the coefficients above with
$2j+3l=M$ and $j\le M/2$ are all even.
\end{proof}

\section{A lift of each complete horizontal class}\label{fixed}
A complete class contains \(p\) roots, so constructing its
polynomial directly would introduce \(p\) coefficients. We need
only its constant term and its two adjacent coefficient ratios.
The cubic satisfied by the \(p\)th powers of the original three
roots lets us recover these quantities by lifting a monic cubic
through order four. The size of that lifting problem is independent
of \(p\).

For $p>\max(5,M)$, introduce a variable $A$ local to the lift
and write $\sigma_j(A)$ for the power sum of the three roots
of $T^3-AT-1$. The identity
\[
 \sigma_m(A)=A^{e_m}U_m(A^3)
 =\sum_{2h+3l=m}\frac{m(h+l-1)!}{h!\,l!}A^h
\]
follows from $-\log(1-At^2-t^3)$. Put
$a=\sigma_p(A)$ and $B=\sigma_{2p}(A)/2$.
The $p$th powers have elementary symmetric functions
$a,a^2/2-B,1$. Their power sums are $P_j(a,B)$ where
\[
 P_0=3,\quad P_1=X,\quad P_2=2Z,\qquad
 P_j=XP_{j-1}+(Z-X^2/2)P_{j-2}+P_{j-3}.
\]
We have $a\equiv0$, $B\equiv A^p\bmod p$ and
$P_M(0,Z)=Z^{e_M}U_M(Z^3)$.

\begin{lemma}[Complete class coefficients]\label{fixture}
Let $u$ be an unramified lift with $U_M(-u)=0$, reducing to a
simple nonzero parameter. Write $H_u$ for the monic degree-$p$
factor of $U_{Mp}$ reducing to $Y^p+u$. For polynomials of degree
$d$ with nonzero leading and constant coefficients put
$t(V)=[Y^{d-1}]V/[Y^d]V$ and $\rho(V)=V'(0)/V(0)$.
There are unique integral coefficients $d_i$, $1\le i\le4$, for
which
\[
 D_u=Z^3+u+d_1XZ+d_2X^2Z^2+d_3X^3+d_4X^4Z
\]
divides $P_M$ modulo $X^5$. Modulo $p^5$ we have
\begin{equation}\label{classlift}
 \begin{aligned}
 H_u(A^3)&\equiv D_u(a,B),& H_u(0)&\equiv u,\\
 t(H_u)&\equiv\tfrac32p(p-2)+d_2p^2,&
 \rho(H_u)&\equiv [A^3]D_u(a,B)/u .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
In the quotient by $Z^3+u$, the cofactor of this cubic in
$P_M(0,Z)$ is a unit since $u$ is a unit and the root is simple.
If the monic cubic has been lifted through order $j-1$, divide
$P_M$ by it, take the degree-$j$ coefficient in $X$ of the
remainder, and divide by that cofactor in the quotient.
Adding $X^j$ times its representative of $Z$-degree below three
corrects the divisor uniquely. For a primitive cube root $\omega$,
$P_M(\omega X,\omega^2 Z)=\omega^M P_M(X,Z)$ by the recurrence.
Uniqueness gives precisely the displayed monomials, of weights
$i+2j\equiv0\bmod3$ for $X^iZ^j$.

Substitution gives divisibility modulo $p^5$ because $p\mid a$.
As $\deg a=(p-3)/2$ and $B$ is monic of degree $p$, the
substituted cubic is monic of degree $3p$. Its reduction $A^{3p}+u$
is coprime to the remaining reduction, even when the latter has
dropped in degree. Monic division and the same unique correction
argument at powers of $p$ identify it with $H_u(A^3)$ modulo $p^5$.
The parameter at its residue is the inverse Frobenius image of $u$.
The bottom terms follow by $a(0)=B(0)=0$.
For the top term use $[A^{p-3}]B=p(p-2)/2$ and
$[A^{(p-3)/2}]a=p$. Only $B^3$ and $d_2a^2B^2$ contribute
at degree $3p-3$.
\end{proof}

\begin{corollary}[A norm test for complete classes]\label{normcut}
In Theorem~\ref{select:general}, if $M$ is even and $J=L$,
write $D=\prod_{i\in J}u_i$ for the corresponding product of
characteristic-zero lifts and $l=[\Q(D):\Q]$. Unless $w=bD$,
\[
 p^5\le\kappa^{l|J|}
       \prod_{\tau:\Q(D)\hookrightarrow\mathbb C}|w-b\tau D|.
\]
For each fixed even $M$ this excludes every irrational such product
of degree at most four for all sufficiently large $p$.
\end{corollary}
\begin{proof}
The complete factors are indexed by the same stable set after
Frobenius. Thus $w\equiv bD\bmod p^5$ by Lemma~\ref{fixture}.
Each $\kappa u_i$ is integral. The norm of
$\kappa^{|J|}(w-bD)$ is therefore a nonzero integer divisible
by $p^5$. Finally $w\le W=O_M(p)$, giving the assertion.
\end{proof}

\begin{corollary}[Multiples of six]\label{sixbranch}
Let $6\mid M$ and let $G_M$ be irreducible of degree $r>0$.
Outside an effective finite set of primes depending on $M$,
reducibility of $E_{Mp}$ requires either at least two marked
residues or a simple root $u\in\Z_p$ of $G_M$ with
$S_{Mp}(u)\equiv0\bmod p^6$. More precisely one side of a
factorization must be monic of constant one, with degree
$h(p-1)$ for $1\le h\le r$, consisting only of long parts
of marked classes.
\end{corollary}
\begin{proof}
The product of the roots of $G_M$ is $3/2$ by the extreme
coefficients. A rational subproduct $D$ of $s$ roots would satisfy
$D^r=(3/2)^s$ by multiplying over the Galois group and using
transitivity, since the products are positive. The valuation at three excludes $0<s<r$.
For each such subset and each $w\mid3$, $b\mid2$, exclude
prime divisors of the nonzero norm of $2^s(w-bD)$, in addition
to the local exceptions of Theorem~\ref{select:general} and
Theorem~\ref{generic}. These are effective finite exclusions.
Thus the short parts on either side are all or none by
\eqref{select:eq}. Take the side $P$ with none. Then $w=b=1$
by the same congruence and $p>5$. Neither end occurs at $p$,
so $P$ consists of $h$ long parts, each necessarily marked.

If $h=1$ the selected residue is fixed by Frobenius and its
simple lift $u$ lies in $\Z_p$. Write $P(Y)(Y+z)=H_u(Y)$.
Then $z=H_u(0)\equiv u\bmod p^5$ by Lemma~\ref{fixture}.
As $S_{Mp}(z)=0$ and $p\mid S'_{Mp}$ coefficientwise,
Taylor expansion at $z$ gives the asserted divisibility by $p^6$.
\end{proof}

\section{The even family at sixteen times a prime}\label{even:sixteen}
Here the two parameters have sum \(24\) and product \(20\).
Taking both complete classes eliminates the quadratic irrationality,
but leaves a denominator that a rational factor cannot have.
Taking just one class retains the irrationality, and a quadratic
norm measures how close its trace can be to a half-integer.
The proof below also accounts for the possibility that a linear
factor separates from either class.
\begin{theorem}\label{even:proof}
For every prime $p$ the polynomial
\[
 E_{16p}(X)=\frac{X^{16p}+1+(1+X)^{16p}}
                    {(X^2+X+1)^{e_{16p}}}
\]
is irreducible over $\Q$.
\end{theorem}

\subsection{Local data and real bounds}
Set $m=16p$, $e=e_m$ and $r=(m-2e)/6$. For now suppose $p>512$.
Writing $u_1,u_2=12\pm2\sqrt{31}$, we have
\[
 U_{16}(Y)=2(Y^2+24Y+20),\qquad
 U_m(0)=pL,\qquad
 L=\begin{cases}
 8(16p-1)/3 & (p\equiv1\bmod3),\\
 16 & (p\equiv2\bmod3).
 \end{cases}
\]
Over an unramified extension containing both parameters we have
\[
 U_m=2G H_{u_1} H_{u_2},\qquad
 G\equiv Y^{(2p-e)/3},\qquad H_u\equiv Y^p+u\pmod p .
\]
Indeed the Frobenius congruence gives these three pairwise coprime
monic factors after division by two, since $20$ and $496$ are units.
Hensel lifting gives the displayed decomposition. Since $p\nmid L$,
$G$ is Eisenstein. In a proper factorization choose an integral
nonconstant factor $P$ omitting $G$ with integral complement and
positive leading coefficient $b$. Put $w=P(0)$. All roots of $U_m$
are negative, and the two horizontal classes have unit constants.
Thus
\[
 b\mid 2,\qquad w>0,\qquad w\mid L.
\]
Recall the coefficient ratios for a degree-$d$ polynomial
\[
 t(V)=\frac{[Y^{d-1}]V}{[Y^d]V},\qquad
 \rho(V)=\frac{V'(0)}{V(0)}.
\]
They add on products and are positive on nonconstant rational
factors here. In particular $2t(P)\in\Z$. The two adjacent
coefficient ratios in the expansion of the power sum give
\begin{equation}\label{even:bounds}
\begin{aligned}
 0<t(P)&\le t(U_m)=m(m-4)/8<32p^2,\\
 0<\rho(P)&\le\rho(U_m)
  =\frac{2r(2r-1)(e+2r)}{(e+1)(e+2)(e+3)}<m^3 .
\end{aligned}
\end{equation}
For the bottom ratio, the binomial indices in the sum for $S_m$
start at $e+2r$ and $e+2r+1$, with complementary factorials
$(e!, (2r)!)$ and $((e+3)!, (2r-2)!)$. At the top they end
at $m/2-1$ and $m/2$.

\subsection{The two coefficient ratios}
For the cubic lift of Lemma~\ref{fixture}, the coefficients through
degree three in its first variable are
\[
 d_1=\frac{323u+433}{155},\qquad
 d_2=\frac{993983u+569048}{961000},\qquad
 d_3=-\frac{19531089u+41597984}{18619375}.
\]
To check the calculation start with $3,X,2Z$ and form
$P_j=XP_{j-1}+(Z-X^2/2)P_{j-2}+P_{j-3}$ through $j=16$.
Modulo $X^4$, replace $Z^3$ by $-u-d_1XZ-d_2X^2Z^2-d_3X^3$
and $u^2$ by $24u-20$. The coefficients of $1,Z,Z^2$ in the
remainder all vanish. Using $1/u=(24-u)/20$ gives
\[
 \Tr(d_2)=3251/125,\quad
 \Tr(d_1/u)=188/25,\quad \Tr(d_3/u)=-14934/3125
\]
where $\Tr$ sums the two conjugates. The class formula gives
\begin{equation}\label{even:class}
 H_u(0)\equiv u,\qquad
 t(H_u)\equiv\tfrac32 p(p-2)+d_2(u)p^2\pmod {p^5}.
\end{equation}
For $K=H_{u_1}H_{u_2}$ we obtain
\begin{equation}\label{even:pair}
\begin{aligned}
 K(0)&\equiv20,\qquad
 t(K)\equiv T_K=\tfrac{3626}{125}p^2-6p,\\
 \rho(K)&\equiv R_K=
 \begin{cases}
 (184p^3-94p^2)/75 &(p\equiv1\bmod3),\\
 -21302p^3/9375-94p^2/75 &(p\equiv2\bmod3)
 \end{cases}
 \qquad\pmod {p^5}.
\end{aligned}
\end{equation}
Indeed the bottom coefficient in the cubic model is the
coefficient of $A^3$ in $B^3+d_1aB+d_3a^3$. The lowest terms of
$(a,B)$ in Lemma~\ref{fixture} are $(p(p-1)A^2/6,pA)$ in the first
case and $(pA,p(2p-1)A^2/6)$ in the second, by the power sum
expansion. Divide by $u$ and sum the two conjugates, using
$\Tr(1/u)=6/5$. This proves \eqref{even:pair}.

In particular $P=bK$ is impossible. Indeed
$250(t(P)-T_K)$ would be an integer multiple of $p^5$ of absolute
value below $8000p^2<p^5$. This would give equality although
$2t(P)$ is integral and $T_K$ has exact denominator $125$.

This leaves the main difficulty. The preceding calculation used
both complete classes. If a class splits, omitting its linear
factor changes both coefficient ratios. The constant term tells
us which changes are possible.
\subsection{Allocation of short parts}
By Theorems~\ref{nine} and~\ref{alg:horizontal} each class is
one factor of degree $p$ or two factors of degrees $p-1,1$ over
the unramified field. Count a complete class as one long and one
short part, tied together when it is irreducible. Let $h,s$ be
the numbers of long and short parts in $P$. In a split residue
field over $\F_p$ a long part contributes $u^{p-1}=1$ to the
constant modulo $p$, and a short part contributes $u$. In the
inert case the classes are interchanged by Frobenius, so the
long parts occur together or are both absent, and likewise for
the short ones. The paired long contribution is $20^{p-1}=1$.
In either case
\begin{equation}\label{even:cost}
 w/b\equiv1,\ u_i,\ 20\pmod p
 \quad\text{according as }s=0,1,2.
\end{equation}
The middle choice requires splitting. Also $h\ge1$, since otherwise
$P$ has degree at most two, excluded by Theorem~\ref{main:small}
and the sixfold correspondence.

\begin{lemma}\label{even:constant}
For $p>700\,000\,000$ one has $s=0$ or $2$, with $w=b20^{s/2}$.
\end{lemma}
\begin{proof}
Put $x=2w/b\in\Z_{>0}$. If $p\equiv2\bmod3$, $x\le32$, so the
only possible value is $2$ by \eqref{even:cost} and the absence of
integer roots of $x^2-48x+80$. Otherwise put $y=2L/x$, a positive
integer. We have
\[
 3xy=16(16p-1).
\]
If $x\ge p$, then $y<86$. In the even cases of \eqref{even:cost}
we would have $p\mid 16+3y x_0$ for $x_0=2$ or $40$. In the odd
case, multiplying $x^2-48x+80\equiv0$ by $(3y)^2$ gives
$p\mid 16^2+48\cdot16\cdot3y+80(3y)^2$.
All three positive integers are smaller than $p$. Thus $x<p$,
which settles the even cases.

In the odd case divide the quadratic congruence by $x$ and use
$3xy\equiv-16$ to get $x-48-15y\equiv0$. A nonzero difference
would be at most $-p$, hence $y\ge(p-48)/15$, giving
$x<1280p/(p-48)<1281$. This contradicts divisibility of
the nonzero integer $x^2-48x+80$ by $p$. Equality gives
$x^2-48x=80(16p-1)$ and
\[
 (x-24)^2=16(31+80p).
\]
After dividing by $16$ the right side is $7$ modulo eight and
the left is an integer square, a contradiction.
\end{proof}

\subsection{One long part}
Assume $p>700\,000\,000$ and $h=1$. Write $u$ for the selected
class parameter. For $s=0$ we have $P(Y)(Y+z)=bH_u(Y)$.
The constant term in \eqref{even:class} and Lemma~\ref{even:constant}
give $z\equiv u\pmod{p^5}$. For $s=2$ we have
$P(Y)=bH_u(Y)(Y+z)$ with $z\equiv20/u=24-u\pmod{p^5}$.
Consequently
\[
 t(P)\equiv R(u):=\tfrac32p(p-2)+d_2(u)p^2-u+\eta
       \pmod {p^5},\qquad \eta\in\{0,24\}.
\]
Let $t=t(P)-\eta-3p(p-2)/2\in\frac12\Z$ and put
\[
 (D_0,A_0,B_0,C_0)=(59582000,2171537847,3311821264,1549608656).
\]
Multiply the two conjugate differences, using $u_1+u_2=24$
and $u_1u_2=20$. We get
\begin{equation}\label{even:norm}
\begin{aligned}
 D_0\prod_{i=1}^2(t(P)-R(u_i))
 &=D_0t^2+(24D_0-C_0p^2)t\\
 &\quad+20D_0-B_0p^2+A_0p^4=k p^5 .
\end{aligned}
\end{equation}
The expression is integral since $16$ divides $D_0,C_0$. One
factor is divisible locally by $p^5$ and the other is integral at
$p$. Neither vanishes since the coefficient of $u$ in $R(u)$ is
nonzero. Thus $k$ is a nonzero integer.

Using $5.5677<\sqrt{31}<5.5678$ in $R$, its two conjugates
divided by $p^2$ lie respectively in $(2,3)$ and $(26,27)$ in
increasing order. On $[0,32]$ the absolute product of the
distances from these points is less than $250$. Indeed outside
them the maximum is at an endpoint, and between them the
product is at most $25^2/4$. By \eqref{even:bounds},
\[
 0<|k|<250D_0/p<22,\qquad
 700\,000\,000<p<250D_0/|k|.
\]
Since $16$ divides $D_0,B_0,C_0$, even a half-integral $t$ leaves
only $A_0p^4$ modulo four. Also $31^3$ divides $D_0,C_0$.
Reducing \eqref{even:norm} gives
\[
 kp\equiv3\pmod4,\qquad
 (kp-A_0)p^2+B_0\equiv0\pmod{31^3}.
\]
For completeness the finite square test is as follows. Put
$Q=31^3$. For each odd $k$ with $|k|\le21$, retain
$1\le j<Q$, $31\nmid j$, satisfying the second congruence at
$p=j$. There are $22$ pairs. For each take
$r_0=j+Q((j-3k)\bmod4)$, which also satisfies $r_0\equiv3k\bmod4$.
Loop over all integers $p\equiv r_0\bmod 4Q$ in the indicated
interval, including the upper endpoint if integral. The
discriminant
\[
 (24D_0-C_0p^2)^2
 -4D_0\big(20D_0-B_0p^2+(A_0-kp)p^4\big)
\]
would equal $(2D_0t+24D_0-C_0p^2)^2$. None of the $415\,984$
integers is a square, by testing nonnegativity and squaring the
integer square root. The loop uses no primality assumption.

\subsection{Both long parts}
When both long parts occur, the two missing linear factors are
best treated as a single quadratic. The sum of its roots and the
sum of their reciprocals differ by a factor determined by its
constant term. This lets us eliminate the unknown sum.

For $h=2$ and $p>700\,000\,000$, $s=2$ gives the excluded case
$P=bK$. By Lemma~\ref{even:constant} we therefore have $s=0$ and
$w=b$. Write $PW=bK$ where $W$ is the monic product of the two
omitted linear factors. Then
\[
 W(0)\equiv20,\qquad t(W)\equiv T_K-t(P)\pmod{p^5}.
\]
Since $\rho(W)=t(W)/W(0)$, additivity gives
\[
 20\rho(P)-t(P)\equiv20R_K-T_K\pmod{p^5}.
\]
The left side is half-integral and $18750$ clears the denominators
on both sides. By \eqref{even:bounds} and \eqref{even:pair}, the
cleared difference has absolute value below
$18750\cdot83000p^3<p^5$. Thus equality holds. For
$p\equiv1\bmod3$, the denominator of $20R_K$ divides $15$,
whereas $T_K$ has denominator $125$, contradicting half-integrality.
For $p\equiv2\bmod3$ we obtain
$\rho(P)=R_K+(t(P)-T_K)/20<0$ by the negative cubic term and
$t(P)<32p^2$. This contradicts \eqref{even:bounds}.

\subsection{The finite range}
\begin{proof}[Completion of the proof of Theorem~\ref{even:proof}]
The preceding cases exhaust the primes above $700\,000\,000$.
For $p\le512$ use the modular certificates in Section~\ref{smallscan}.
For the intermediate range the scan in Section~\ref{gpu} gives exactly
three primes for which at least one of $S_{16p}(u_i)$ vanishes
modulo $p^2$. At any other prime each class has a single local
factor by Theorem~\ref{alg:horizontal}. The two together are
impossible by \eqref{even:pair}, and a single class would give
$w\equiv bu_i\bmod p^5$. This would force the nonzero integer
$w^2-24bw+20b^2$ to be divisible by $p^5$ although its absolute
value is at most $(43p+48)^2<p^5$.

At the three exceptional primes the table uses a lift $u$ of
the defective root of $u^2-24u+20=0$ modulo $p^3$. Its final two
columns are $S_{16p}(u)/p^2$ and $S_{16p}(24-u)/p$, reduced
modulo $p$.
\[
\begin{array}{r|r|rr}
 p&u& S_{16p}(u)/p^2&S_{16p}(24-u)/p\\\hline
 5003&58082684273&1815&165\\
 8887&665134858048&3010&8005\\
 6150863&197786669589613992144&2455900&295643
\end{array}
\]
These entries follow by squaring $T$ in the quotient by
$T^3+uT+u$ modulo $p^3$ and applying $a+bT+cT^2\mapsto3a-2uc$,
then replacing $u$ by $24-u$ for the last column. Thus just
one class can lose a singleton. For each of these primes, testing
$b=1,2$ and the positive divisors $w$ of $L$ in \eqref{even:cost}
leaves only $s=0$ and $w=b$. Explicitly the tests for $s=1,2$
are $p\mid w^2-24bw+20b^2$ and $p\mid w-20b$ respectively.
Since $h\ge1$, $P$ consists of the long part of the defective
class. Its omitted root $-z$ satisfies
$z\equiv u\bmod p^5$ by \eqref{even:class}. Here the two residues
are rational, so the class parameter is the actual Hensel lift
of the tabulated $u$. From $U_m(-z)=0$ we would get
$S_m(u)\equiv0\bmod p^3$, contradicting the penultimate column.
The exact checks of the cubic model, the norm identity, the
discriminants and the three lifts are in \texttt{check\_sixteen.py}.
This concludes the proof by the sixfold correspondence.
\end{proof}

\section{The two remaining allocations at seventeen}\label{seventeen}
The quadratic at seventeen has constant term one. Consequently
the product of both short parameters and the empty product have
the same reduction. There is a second change from the even case.
The leading coefficient now has a factor \(p\), and a rational
divisor can contain the additional local factor at infinity.
We first describe the two possibilities that survive these
constraints and then derive the coefficient tests that distinguish
them.

Set $m=17p$, $p>512$ prime, $e=e_m$ and put
\[
 H=\begin{cases}1&p\equiv1\bmod3,\\
 (17p-1)/6&p\equiv2\bmod3.\end{cases}
\]
In particular $U_m(0)=17pH$. Write $u_1,u_2$ for the roots of
$f(u)=u^2-5u+1$ and $K=H_{u_1}H_{u_2}$. Theorem~\ref{alg:gap}
and Lemma~\ref{fixture} give
\[
 U_m=17GCK,
 \qquad \deg G=(p-e)/3,\quad \deg C=(p-1)/2,
\]
where $G$ is the monic factor at the positive valuation edge and
$C$ is the factor at the negative edge, with leading coefficient $p$.
All identities of local divisors are taken in a common unramified
extension. A marked class has a unique linear factor there, denoted
$Y+z_i$ for $H_{u_i}$. Its residue is the inverse Frobenius image
of $u_i$. Marking is stable under Frobenius.

\begin{theorem}[Double omission and exchange]\label{odd:main}
For $p>700\,000\,000$, reducibility of $E_{17p}$ requires
\begin{equation}\label{double:def}
 S_{17p}(N)=0\quad\text{in}\quad
 (\Z/p^2\Z)[N]/(N^2-5N+1).
\end{equation}
More precisely there is an integral factor $P$ of $U_m$ missing $G$,
with $b\mid17$, $b>0$, $\delta\in\{0,1\}$ and, after indexing, one
of the following descriptions.
\begin{align*}
 p\equiv1\bmod3:\quad&
 P=\frac{bC^\delta K}{(Y+z_1)(Y+z_2)},\qquad P(0)=b,\\
 p\equiv2\bmod3:\quad&
 P=bC^\delta H_{u_1}\frac{Y+z_2}{Y+z_1},\qquad P(0)=bv,\\
 &v\in\Z_{>0},\qquad v\equiv5\bmod6,\qquad v^2-5v+1=17p.
\end{align*}
In the second case the quadratic splits modulo $p$.
\end{theorem}

\subsection{Signed model at the negative edge}
The roots belonging to \(C\) have negative valuation, so a
calculation with monic integral factors would lose control of
the leading coefficient. A product over inverse pairs of \(p\)th
roots of unity gives a model with the correct leading term.
Its precision will allow us to compare the first two real moments
as exact rational numbers.

Write $\epsilon=1$ or $-1$ according as $p\equiv1$ or $-1\bmod3$.
For a degree-$d$ polynomial set $e_2(V)=[Y^{d-2}]V/[Y^d]V$,
and $\mu_2(V)=t(V)^2-2e_2(V)$. It is the sum of the squared
roots and is additive on products.

\begin{lemma}\label{odd:C}
Define $C_*(A^3)=1-\sigma_p(A)\sigma_{-p}(A)$ using the roots
of $T^3-AT-1$ also for negative powers. Then
$C\equiv C_*\bmod p^{17}$, $C_*(0)=1$ and
\begin{align*}
 c_1=[Y]C_*&=\epsilon p^2(p-\epsilon)/6,\\
 c_2=[Y^2]C_*&=-p^2(p-\epsilon)(p+2\epsilon)
             (p^2+14\epsilon p-27)/6480,\\
 T_C=t(C_*)&=(p-1)(p-35)/24,\\
 R_C=\mu_2(C_*)&=(p-1)(p^3+p^2-349p+10451)/1440 .
\end{align*}
\end{lemma}
\begin{proof}
For a nontrivial $p$th root of unity $\eta$ put
$\lambda=2-\eta-\eta^{-1}$. For the three cubic roots $x,y,z$,
\[
 z^3-\lambda=(x+\eta y)(x+\eta^{-1}y)/(xy),\qquad
 \prod_{t=x,y,z}(t^3-\lambda)=(1-\lambda)^3+\lambda A^3.
\]
Use $xy=1/z$, $x+y=-z$ for the first identity and $t^3=At+1$
for the second. Multiplying over inverse pairs gives
\[
 p\prod_{\{\eta,\eta^{-1}\}}\left(A^3+\frac{(1-\lambda)^3}{\lambda}\right)
 =\prod_{\rm cyc}\frac{x^p+y^p}{x+y}
 =1-\sigma_p(A)\sigma_{-p}(A),
\]
using $\prod\lambda=p$ and $xyz=1$. In particular $C_*$ has
integral coefficients by the traces. For explicit coefficient
extraction put
\[
 a_h=\frac{p(h+l-1)!}{h!\,l!}\ (2h+3l=p),\qquad
 b_h=\frac{(-1)^hp(h+l-1)!}{h!\,l!}\ (h+3l=p),
\]
with value zero when $l$ is not a nonnegative integer. These are
the coefficients of the two power sums, from the logarithms of
$1-At^2-t^3$ and $1+At-t^3$. With $f_0=e_p$, $k=(p-3)/2$,
the bottom two entries are $-a_{f_0}b_{3-f_0}$ and
$-a_{f_0+3}b_{3-f_0}-a_{f_0}b_{6-f_0}$. The leading term is
$p$. The next two coefficients divided by $p$ are
\[
 -\frac{1}{p}\sum_{j=0}^i a_{k-3j} b_{p-3(i-j)}
 =\begin{cases}
 (p-1)(p-35)/24&i=1,\\
 (p-1)(p^3-119p^2+2391p-9009)/1920&i=2 .
 \end{cases}
\]
Substituting in $\mu_2$ gives the formula. The normalized top
coefficients here are integers because every $a_h$ is divisible by $p$.

At $X=\eta-1$ the numerator $F_m$ has value $(\eta-1)^m$,
and its derivative has valuation one since $\eta^{m-1}$ is a
unit. Hensel's lemma gives a root with displacement of valuation
$m/(p-1)-1$. Its invariant $Y=J(X)$ differs from
$-(1-\lambda)^3/\lambda$ by valuation at least
$m/(p-1)-1-4/(p-1)>16$, by clearing both denominators.
The model values have valuation $-2/(p-1)$. They are distinct
even at this precision: the differences of distinct $\lambda$'s
have valuation $2/(p-1)$ by factoring their difference, and
$1/\lambda-3+3\lambda-\lambda^2$ then separates them with
difference of valuation $-2/(p-1)$. We obtain the full degree of
$C$. In the differences of elementary symmetric functions, the
remaining roots lose less than one valuation unit, restored by
the leading $p$. Since the differences lie in $\Q_p$, their
valuations are at least seventeen.
\end{proof}

\subsection{Bounds and the two ends}
For every integral factor $V$ with positive leading coefficient,
\begin{equation}\label{odd:bounds}
 t(V)\le t(U_m)=\frac{(m-5)(m-7)}{24}<13p^2,\quad
 \mu_2(V)<169p^4,\quad \rho(V)<m^3.
\end{equation}
Indeed the top coefficient ratio is given by the binomial formula
in Theorem~\ref{select:general}. For the bottom take $l=(m-2e)/3$.
The ratio is $l(l-1)(e+l)/((e+1)(e+2)(e+3))$. All three quantities
are nonnegative and additive. Also $t(V),\mu_2(V)$ are integers.
Their only possible denominators come from $17,p$. At either prime
$q$, the top drops by $(q-1)/2$ modulo $q$ by Frobenius, since
$m/q$ is odd and prime to $q$. The edge has height one so each root
has valuation at least $-2/(q-1)$. Both the sum and the sum of
squares have valuation greater than $-1$ and are rational.

\begin{lemma}\label{ends17}
Neither $G$ nor $GC$ can be a rational factor up to a scalar.
No integral divisor omitting $G$ can consist solely of $C$ and at
most two short factors, with or without the $C$ factor, unless it
is constant. For the assertion involving two short factors we
assume $p>700\,000\,000$.
\end{lemma}
\begin{proof}
For the first claim use
\[
 A^eG(A^3)\equiv B+\tfrac52 a^2\bmod p^5 .
\]
Indeed the terms of weight at most four in $P_{17}(X,Z)/17$,
with $X,Z$ of weights one and two, are $Z+5X^2/2$.
To see this, expand $-\log(1-Xt-(Z-X^2/2)t^2-t^3)$ at $t^{17}$.
The terms have weights two modulo three. At weight two the two
contributions are $Z-X^2/2$ and $3X^2$. Substitution of
$Z=-5X^2/2$ leaves zero modulo $X^5$. As in Lemma~\ref{fixture},
the monic lift of $A^p$ is unique. The remaining reduction has
unit constant after removing that power of $A$.

At offsets three and six the model has coefficients
\[
 T_G=3p^2-p,\qquad E_G=p(p-5)(18(p^2-7p)+36)/72.
\]
For the second entry combine
$[A^{p-6}]B=p(p-5)(p-4)(p-3)/24$ with
$[A^{(p-9)/2}]a=p(p-5)(p-7)/24$ and the leading term of $a$.
They are integers since the product of the three consecutive
integers here includes two even numbers, one divisible by four.
Thus $R_G=T_G^2-2E_G=17p^4/2-35p^2/2+5p$.
A rational multiple $V$ of $GC^\eta$, $\eta\in\{0,1\}$, would have
\[
 t(V)=T_G+\eta T_C,\qquad \mu_2(V)=R_G+\eta R_C .
\]
In fact these equalities hold modulo $p^5$ by the two lifts (division
by $p$ in $C$ loses only one digit). The models are positive and
below $4p^2,10p^4$ respectively. By \eqref{odd:bounds} the
differences are integers of absolute value below $p^5$.

The largest absolute root of $V$ must then lie strictly between
$2.7p^2$ and $3.1p^2$, by $\mu_2(V)/t(V)$ and $t(V)$.
For any root of $U_m$ take the corresponding ratio $X$ of the
two conjugate cubic roots, with $|X|=1$ and $|1+X|<1$,
as in Proposition~\ref{allindex}. Write $X=-\exp(2\pi i t)$
up to conjugation, $0<t<1/6$, and $\lambda=4\sin^2(\pi t)$.
Its absolute invariant is $(1-\lambda)^3/\lambda$ and
$2|\sin(\pi mt)|=(2\sin(\pi t))^m$ by $F_m(X)=0$.
Hence $|mt-j|\le1/6$ for some nonnegative integer $j$.
For $j\le1$, the invariant is at least
$m^2/(4\pi^2(7/6)^2)-3>5p^2$. For $j\ge2$ it is at most
$1/(4\sin^2(11\pi/(6m)))<2.3p^2$, using
$\sin x\ge x-x^3/6$ at the stated endpoint. This excludes both
possibilities.

For the other claim, a divisor without $C$ would have invariant
degree at most two, contrary to Theorem~\ref{main:small}.
Otherwise write it as $P=bCW$, with $b\mid17$, $W$ monic of
degree $s\le2$, and $w=P(0)\mid17H$. By Lemma~\ref{odd:C},
$W(0)\equiv w/b\bmod p^{17}$ and $t(W)\equiv t(P)-T_C\bmod p^{16}$,
where for degree zero we put $t=0$. In the product $bCW$ the
coefficient of $Y^2$ is therefore congruent modulo $p^{16}$ to
\[
 wc_2+
 \begin{cases}
 0&s=0,\\
 bc_1&s=1,\\
 b(c_1(t(P)-T_C)+1)&s=2 .
 \end{cases}
\]
For $p>512$ the formulas give $-c_2>p^6/7000$,
$|c_1|<p^3/5$ and $|t(P)-T_C|<13p^2$. The integer is
negative for $s\le1$ since $17p^3/5<p^6/7000$.
For $s=2$ use $p>700\,000\,000$ to get
$17(13p^5/5+1)<p^6/7000$ as well.
Its magnitude is below $100p^7$. The actual coefficient is
nonnegative and at most $w\rho(U_m)^2/2<49p\,m^6$ by positivity.
Their difference is smaller than $p^{16}$, a contradiction.
\end{proof}
\subsection{The short product and the two traces}
Choose $P$ as in Theorem~\ref{select:general}. Write $h=|L|$ and
$s=|J|$. We have $h>0$ by Lemma~\ref{ends17}, $b\mid17$,
$w=P(0)\mid17H$. A singleton set of either type forces splitting
by Frobenius stability. Write $b'=17/b$ and $w'=17H/w$.

\begin{lemma}\label{short17}
For $p>700\,000\,000$, if $s$ is even then $w=b$.
If $s=1$ then $p\equiv2\bmod3$ and $v=w/b$ is an integer
satisfying $v^2-5v+1=17p$ and $v\equiv5\bmod6$.
\end{lemma}
\begin{proof}
When $s$ is even the product condition is $w\equiv b\bmod p$.
If $w\ne b$ then $w>p$, forcing $H=(17p-1)/6$ and $w'<49$.
Now $p\mid6bw'+17$, too small to be possible.

For $s=1$, $p$ divides the nonzero integer $w^2-5bw+b^2$,
whose magnitude is bounded by $(w+b)^2$. Thus $w\ge\sqrt p-17$,
again forcing $H=(17p-1)/6$. Put $v=w/b$ and $y=6w'/b'$.
The complementary divisor gives $vy=17p-1$, so modulo $p$
\[
 0\equiv v+1/v-5\equiv v-y-5,\qquad y^2+5y+1\equiv0.
\]
Clearing the latter gives $6w'\ge\sqrt p-5b'$ by bounding
$(6w')^2+5b'(6w')+b'^2$ by $(6w'+5b')^2$.
In particular $w<300\sqrt p$ and $w'<50\sqrt p$ from
$ww'<49p$. Therefore $17(v-y-5)$ is an integer of absolute value
at most $17(600\sqrt p+5)<p$. It vanishes. The resulting equation
$v^2-5v+1=17p$ is monic, so $v$ is integral. Since $b'$ is
coprime to six, $v-5=6w'/b'$ gives the congruence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{odd:main}]
The three coefficients in Lemma~\ref{fixture} are
\[
 d_1=(52u+38)/21,\qquad d_2=(1118u-149)/882,\qquad
 d_3=-(9356u+27745)/9261 .
\]
These can be verified by reducing $P_{17}$ first by the displayed
monic cubic in that lemma, then by $X^4$ and $u^2-5u+1$.
The three traces of $d_2,d_1/u,d_3/u$ are $6,14,-17$.
Hence modulo $p^5$ we obtain $K(0)\equiv1$ and
\begin{align*}
 t(K)&\equiv T_K=9p^2-6p,\\
 \rho(K)&\equiv R_K=
 \begin{cases}
 5p^3+7p^2(p-1)/3 & p\equiv1\bmod3,\\
 -37p^3/3-7p^2/3 & p\equiv2\bmod3.
 \end{cases}
\end{align*}
For the last identity the lowest terms of $(a,B)$ in the two cases
are $(p(p-1)A^2/6,pA)$ and $(pA,p(2p-1)A^2/6)$.
Insert these into $B^3+d_1aB+d_3a^3$ and divide by $u$ before
adding. In particular the sign of the cubic term changes.

Suppose $h=1$. A single complete class would give $w\equiv bu\bmod
p^5$ by Lemmas~\ref{fixture} and~\ref{odd:C}, impossible since
\[
 0<|w^2-5bw+b^2|\le(49p+17)^2<p^5.
\]
If $s=1$ only the exchange remains, and Lemma~\ref{short17}
gives its conditions. For $s=0$ the omitted parameter $z$ is
congruent to $u$ modulo $p^5$ by $w=b$. For $s=2$ the added
parameter is congruent to $1/u=5-u$. In either case
\[
 t(P)\equiv R(u)=\delta T_C+\tfrac32p(p-2)+d_2(u)p^2-u+\eta
       \pmod{p^5},\qquad \eta\in\{0,5\}.
\]
The integer $37044\prod_{i=1}^2(t(P)-R(u_i))$ is nonzero,
since the coefficient of $u$ is nonzero. For integrality use
$\Nm(d_2)=20915/37044$, $\Tr(d_2)=6$ and $882\mid37044$,
$4\mid37044$. One local difference is divisible by $p^5$.
But $0<R(u_i)<13p^2$ by $0<u_i<5$, so the absolute value is
at most $37044\cdot169p^4<p^5$. This is impossible.

Now $h=2$. Taking both short parts would leave only $G$ or $GC$
on the opposite side. For $s=1$ the omitted parameter satisfies
$z\equiv1/v\bmod p^5$ by the constant term. Thus
\[
 v(t(P)-\delta T_C-T_K)+1\equiv0\pmod{p^5}.
\]
Its absolute value is less than $30p^2v+1<p^5$ by the proof
of Lemma~\ref{short17}. Equality to zero contradicts $v>1$.

Finally $s=0$ gives $PW=bC^\delta K$ with
$W=(Y+z_1)(Y+z_2)$. Put $T=\delta T_C+T_K-t(P)$.
Modulo $p^5$ we have $W(0)\equiv1$, $t(W)\equiv T$ and
$\rho(W)\equiv T$. Consequently
\begin{equation}\label{rho17}
 \rho(P)=\delta c_1+R_K-T .
\end{equation}
Indeed the congruence is exact after multiplication by $3b$,
since $w=b$, $|T|<13p^2$ and $51(17^3+20)p^3<p^5$.
For $p\equiv2\bmod3$ the right side is negative, a contradiction.
This leaves the double omission for $p\equiv1\bmod3$.

Both remaining allocations require both classes to split internally.
Their values therefore vanish modulo $p^2$ at both lifts, and
the two distinct residues give \eqref{double:def} by interpolation.
\end{proof}

\begin{corollary}[A further moment test]\label{moment:test}
In the double omission put $Q=U_m/P$, $\eta=1-\delta$.
With the preceding notation one necessarily has
\[
 t(Q)=T_G+\eta T_C+T,\qquad
 \mu_2(Q)=R_G+\eta R_C+T^2-2,\qquad T\equiv5\bmod p .
\]
\end{corollary}
\begin{proof}
Here $Q=(17/b)GC^\eta W$. The reduction of $W$ has linear
coefficient five, and its first two moments are $T,T^2-2$
modulo $p^5$. Apply the two end models and integrality from
\eqref{odd:bounds}. The magnitudes of both second moments
are below $180p^4$ and of both first moments below $18p^2$,
so the congruences force equality.
\end{proof}

\subsection{Recovering both ends without factoring at index \texorpdfstring{$Mp$}{Mp}}
The integer \(T\) in Corollary~\ref{moment:test} appears to
introduce an additional search. In fact, once the prime and the
local selection are fixed, the short roots determine its residue
to a precision exceeding its possible range. The same argument
recovers the first coefficients at both ends of a proposed
factor for any fixed multiplier.
\begin{theorem}[Recovery from the short roots]\label{recovery}
Assume the hypotheses of Theorem~\ref{select:general} and suppose
\[
 W<p^5,\qquad \kappa m^2<p^5,\qquad Wm^3<p^5 .
\]
For each choice of $J,L,b,\delta$ in that theorem there is at
most one possible triple
\[
       w=P(0),\qquad B_1=b\,t(P),\qquad B_0=P'(0).
\]
The three integers can be found, or the choice discarded, with
$O_M(\log p)$ arithmetic operations modulo $p^6$ in an unramified
extension, given the roots of $G_M$ in the residue field. In
particular this applies at sixteen and seventeen for $p>700\,000\,000$.
For fixed $M$ the size hypotheses hold at all sufficiently large $p$.
\end{theorem}
\begin{proof}
Label each residue $\nu_i$ by the lifted parameter $u_i$ satisfying
$u_i\bmod p=\nu_i^p$, $G_M(u_i)=0$. This choice accounts for
the Frobenius in Lemma~\ref{fixture}. For every separated class in
$J\mathbin{\triangle}L$, let $-z_i$ be its unique short root.
One need not construct a degree-$p$ factor to find it. Start with
$z^{(1)}$ lifting $\nu_i$. Writing $S=S_m$, apply
\[
 z^{(j+1)}=z^{(j)}-p^j
 \left(\frac{S(z^{(j)})}{p^{j+1}}\right)
 \left(\frac{S'(z^{(j)})}{p}\right)^{-1}
 \pmod {p^{j+1}},\qquad 1\le j\le4,
\]
where the two parenthesized quantities are evaluated modulo $p$.
The mark supplies divisibility at the first step and
\eqref{alg:ass} supplies the unit. Taylor expansion proves the
induction, since the quadratic coefficient is a multiple of $p$
and $3j\ge j+2$. This determines $z_i\bmod p^5$ uniquely. To
evaluate $S,S'$ together, compute the trace of the $m$th power
of the companion matrix at $z^{(j)}+\varepsilon$ with
$\varepsilon^2=0$, by binary powering modulo $p^6$.

The case $M=3$ has no proper selection since the sole part is
the indivisible negative edge. For the other odd $M$ let $C$ denote the factor for the negative edge with
leading coefficient $p$. The proof of Lemma~\ref{odd:C} applies
unchanged to odd $M\ge5$. Indeed $F_m(\eta-1)=(\eta-1)^m$,
the derivative still has valuation one and the displacement in
the invariant has valuation at least
$m/(p-1)-1-4/(p-1)>M-1$. Thus $C\equiv C_*\bmod p^M$,
giving $C(0),\rho(C)$ modulo $p^5$ and $t(C)$ modulo
$p^{\min(5,M-1)}$ after division by $p$.
For even $M$ put $C=1$ and $t(C)=\rho(C)=0$.

Put $\epsilon_i=[i\in J]-[i\in L]$. In the local factorization
we have the exact identity of rational functions
\[
 P=b C^\delta\prod_{i\in L}H_{u_i}
       \prod_{\epsilon_i\ne0}(Y+z_i)^{\epsilon_i}.
\]
Evaluate at zero, add the top ratios and add the bottom logarithmic
derivatives. Modulo $p^5$ (modulo $p^4$ for $B_1$ when $M=5$)
the results are
\begin{align*}
 w&\equiv b\prod_{i\in L}u_i\prod_{\epsilon_i\ne0}z_i^{\epsilon_i},\\
 B_1&\equiv b\left(\delta T_C+\sum_{i\in L}t(H_{u_i})
                    +\sum_{\epsilon_i\ne0}\epsilon_i z_i\right),\\
 B_0&\equiv w\left(\delta c_1+\sum_{i\in L}\rho(H_{u_i})
                     +\sum_{\epsilon_i\ne0}\epsilon_i/z_i\right).
\end{align*}
Terms with $\delta=0$ are omitted. Use Lemma~\ref{fixture} for
the two ratios. The bottom coefficient only requires degrees at
most three in $A$, computable from the lowest terms of $a,B$
given in the proof of Theorem~\ref{odd:main}. All cubic corrections
depend on $M$ and have bounded degree for fixed $M$.

Here $B_1$ is an integer, since its only possible denominator
is $p$ and the valuations of all roots are greater than $-1$
by Theorem~\ref{alg:gap}. The integer $B_0$ is $w\rho(P)$.
The extreme coefficient formulas for $U_m$ give
$t(U_m)<m^2$ and $\rho(U_m)<m^3$. For the latter use the ratio
in the proof of \eqref{odd:bounds}, valid also for $e=0$.
For the former use \eqref{even:bounds} or \eqref{odd:bounds}
according to parity. Positivity now puts all three integers in
$[0,p^5)$. When $M=5$ we also have
$B_1\le5t(U_m)<125p^2/24<p^4$. Take least residues and reject values outside the
bounds or failing $w\mid W$. As $W\le M^2p$ the final size claim
follows, and the bounds also hold in the two stated applications.
\end{proof}

Two inexpensive further tests follow. For $Q=U_m/P$ and
$d=\deg P$, the Cauchy inequalities for distinct positive
root magnitudes require
\[
 \frac{B_1B_0}{bw}\ge d^2,\qquad
 \left(t(U_m)-\frac{B_1}{b}\right)
 \left(\rho(U_m)-\frac{B_0}{w}\right)\ge(\deg U_m-d)^2 ,
\]
with equality only for the corresponding degree one.
In the double omission $T$ is recovered as
$\delta T_C+T_K-B_1/b$. There is also a sixth digit test
\[
             Y^2+TY+1\ \mid\ U_{17p}(Y)\pmod{p^6}.
\]
Indeed the omitted product $W$ in Corollary~\ref{moment:test}
is congruent to this quadratic modulo $p^5$. In the quotient
by the proposed quadratic, $W$ is therefore a multiple of $p^5$,
while $U_{17p}/W$ is a multiple of $p$ since both residues occur
with multiplicity $p$ before division. Multiplying proves the test.
These are necessary conditions, with no converse asserted.
In Section~\ref{gpu} there are five individual marked residues.
Applying the iteration to those residues gives
$v_p(z_i-u_i)=1$ in the three even cases and $2$ in the two odd
cases, as checked in \texttt{short\_roots.py}.

\section{Finite certificates for the two multipliers}\label{finite}
The proofs use three finite tests. For small indices it suffices
to intersect the possible degrees at several auxiliary primes.
For larger indices we work in a quadratic algebra and lift only
the exceptional residues. The equation for the exchange allows
one further simplification. We can enumerate the parameter \(v\)
instead of all primes in the interval.

\subsection{Modular degree profiles}\label{smallscan}
For each $M=16,17$ and all $97$ primes $p\le512$, use the
explicit coefficient formula for $U_{Mp}$. At each successive odd
prime $q$ not dividing its leading coefficient, factor the reduction
and start with the set $\{0\}$. For every modular factor of degree
$j$, replace the set $D$ by $D\cup(j+D)$, counting multiplicities
one at a time. Intersect these sets for consecutive admissible $q$,
restricting to $1\le d\le\deg U_{Mp}/2$. A rational factorization
would give a member of every set by Gauss's lemma and preservation
of degree, even for nonsquarefree reductions. All $194$ intersections
are empty using primes below $1000$. The program \texttt{profiles.py}
lists the primes used for each degree. It also performs the six
fixed checks in Theorem~\ref{dyadic}.

\subsection{Two quadratic algebras}\label{gpu}
For $512<p\le700\,000\,000$ take $(\alpha,\beta)=(24,20)$ or
$(5,1)$ at $M=16$ or $17$, respectively. In
$(\Z/p^2\Z)[u]/(u^2-\alpha u+\beta)$ write
\[
 S_{Mp}(u)=p(x+yu),\qquad 0\le x,y<p.
\]
Divisibility by $p$ follows from the trace at $M$ and Frobenius.
By separability there is at least one marked class precisely when
$x^2+\alpha xy+\beta y^2=0\bmod p$. The complete list from the
two computations is
\[
\begin{array}{r|rrr}
 M&p&x&y\\\hline
 16&5003&1472&3428\\
 16&8887&3939&8522\\
 16&6150863&4629634&3470805\\
 17&1429&380&623\\
 17&2347&2054&604
\end{array}
\]
For reproduction enumerate the primes by sieving, initialize
$R=1$ and $D=T$ modulo $T^3+uT+u$, and read the exponent $Mp$
from low to high bits. Multiply $R$ by $D$ at each set bit and
square $D$ after each bit. For $R=a+bT+cT^2$ take $3a-2uc$.
Both implementations give $36\,252\,834$ primes of sum
$12\,340\,337\,443\,933\,160$. The ordinary sums are
\[
\begin{array}{r|rr}
 M&\sum x&\sum y\\\hline
 16&6170110314034443&6170023293189089\\
 17&6170397810773997&6169665272947607
\end{array}
\]
Each computation tests every individual norm. In \texttt{blocks.cu}
the modulus $q=p^2$ is below $2^{59}$. Montgomery multiplication
with $R=2^{64}$ uses $v=-q^{-1}\bmod R$ and computes
$(ab+((abv)\bmod R)q)/R$, subtracting $q$ if needed.
The carry from the low words is exactly $[ab\not\equiv0\bmod R]$.
The largest unsigned scalar multiplier is $24$, with $24q<2^{64}$.
In \texttt{recheck.cpp} the independent odd sieve and direct
convolution use signed 128-bit products bounded by $27q^2<2^{127}$.
Both runs reduce the mixed terms of the norm before multiplication
by $\alpha,\beta$.

\subsection{Completing the bounded test at seventeen}
For an unmarked pair of classes, Lemma~\ref{ends17} leaves only
one complete class, possibly together with $C$. The norm bound
$(49p+17)^2<p^5$ in the proof of Theorem~\ref{odd:main} already
excludes this for all $p>512$.

Both exceptional primes at seventeen are $1\bmod3$, so $w,b\mid17$.
The four pairs $w,b\in\{1,17\}$ give nonzero
$w^2-5bw+b^2$ of absolute value below $p$. Thus $s$ is even
and $w=b$. As exactly one class is marked, $h=0$ would allow at most one short part, excluded by Lemma~\ref{ends17}. The only possibilities
left are $h=1$, $s=0$ or $2$. In both, the parameter of the
separated linear factor satisfies $z\equiv u\bmod p^5$ for the
marked root $u$ by the constant calculation of
Theorem~\ref{odd:main}. This forces $S_{17p}(u)\equiv0\bmod p^4$.
Instead, lifting $u=-x/y\bmod p$ twice by
$u\mapsto u-f(u)/(2u-5)$ modulo $p^4$ gives
\[
\begin{array}{c|rr}
 p&S_{17p}(u)/p^3\bmod p&S_{17p}(5-u)/p\bmod p\\\hline
 1429&212&1017\\
 2347&2026&87
\end{array}
\]
by the same cubic powering, a contradiction.

\subsection{Sieve in the exchanged parameter}\label{vsieve}
For $p\equiv2\bmod3$ the bound can be increased without
sieving every prime. By Theorem~\ref{odd:main} a counterexample
in $700\,000\,000<p<2^{60}$ supplies a positive integer $v$
satisfying
\[
 v\equiv5\bmod6,\qquad p=(v^2-5v+1)/17,\qquad
 S_{17p}(v)\equiv0\bmod p^2.
\]
The last congruence follows from \eqref{double:def} since $f(v)$
is a multiple of $p$ and $S'_{17p}$ is divisible by $p$.
Indeed Hensel lift the simple root $v\bmod p$ of $f$ first.
Direct evaluation of the quadratic at $4\,427\,151\,000$
bounds $v$ from above.

The exact enumeration in \texttt{exchange.cpp} is as follows.
For each $r=5,11,\ldots,101$ with $17\mid r^2-5r+1$, take
$v=r+102i$ up to the indicated bound. The quotient $p$ is an
integer polynomial in $i$. For each prime $5\le q\le10^4$,
evaluate that polynomial at $0\le i<q$ and strike every
progression giving zero, also for $q=17$. Restrict to the
indicated open interval for $p$. All required primes survive
these deletions. For each remaining integer compute the two digits
of $S_{17p}(v)$ in base $p$ using the rank-three quotient.
For multiplication the digits of $(a+pb)(c+pd)$ are
\[
 ac\bmod p,\qquad \big(\lfloor ac/p\rfloor+ad+bc\big)\bmod p .
\]
Every intermediate digit product sum is below $3p^2<2^{122}$.
Read the exponent in 128 bits. Of $15\,688\,511$ candidates,
$6\,527\,803$ have first digit zero and none have both digits zero.
An independent program \texttt{second.cpp} tests the conjugate
residue $5-v$ with arbitrary precision. It removes multiples
of $5,7,11,13$ and then imposes $2^{p-1}=1\bmod p$, which
preserves every required prime. It uses $Y=-T$ and
$Y^3=(5-v)(1-Y)$. There are $6\,527\,803$ candidates for this second test. None survives.
This completes the claimed interval for the exchange.
Beyond that interval the number of possible primes in this
progression up to $X$ is $O(\sqrt X)$ by the quadratic formula.

\section{Scope of the results}
Theorem~\ref{even:proof} and Section~\ref{finite} complete
Theorem~\ref{main:pair}. At \(17p\), a putative factorization
outside the certified ranges must still satisfy
\eqref{double:def}. The two remaining cases require different
arguments.

For \(p\equiv1\pmod3\), a factor must omit the short roots from
both classes. Theorem~\ref{recovery} determines the integer \(T\)
for each proposed selection, and the resulting quadratic must
divide \(U_{17p}\) modulo \(p^6\). A uniform exclusion of these
quadratics would settle this case.

For \(p\equiv2\pmod3\), a factor must exchange the two short
roots. The equation \(17p=v^2-5v+1\) restricts the primes to a
quadratic sequence. Section~\ref{vsieve} treats this sequence up
to the stated bound. Whether the necessary local conditions
can hold at larger primes remains open.

The selection argument assumes \(M\ge2\), so the prime-index
problem requires a separate step. The small-degree theorem
already has a geometric consequence at prime indices. For any
odd prime \(p\ge29\), the section
\[
         U^p+V^p=W^p,\qquad U+V=W
\]
contains no closed point of degree \(3\) through \(23\) over
\(\Q\). Indeed the chart \(V=1\) gives \(F_p\). The removed
factors have degrees one or two, and the point with \(V=0\)
is rational. This degree bound still allows several factors
of larger degree.
\section{Code and reproducibility}
For the code, data and reference outputs for all three papers, see \cite{NormCode} (Zenodo DOI \href{https://doi.org/10.5281/zenodo.25884860}{10.5281/zenodo.25884860}). Build and test instructions are in the README file in the Verification directory.

The algebra directory contains the endpoint, height and sieve programs. The two quadratic computations use different finite-field tests. The cubic calculation was performed on an NVIDIA GeForce RTX 3050 Laptop GPU with 6 GB and independently on a CPU. Counts agree at all 31 primes, including the final eight triples. Use \texttt{constants.py} and \texttt{check4.py} for rational bounds and \texttt{firstjet.cpp} for the simultaneous quartic test. For the latter, the total over the six rows is $254788$.

For each prime $5\le p<10^7$ a second CUDA program and independent CPU implementation used binary powering modulo $p^2$ in the respective quotient rings at six and seventeen. Both found $19$ in the first test and only the excluded prime $17$ in the second. The three sums of least residues after division by $p$ are
\[
 1599529238417,\qquad1602413296337,\qquad1601738023204 .
\]
These are checksums, not substitutes for the modular tests. The powers directory contains the exact higher-level routines for nineteen. The larger two-multiplier computations in Section~\ref{finite} use \texttt{blocks.cu} and \texttt{recheck.cpp}. The two parameter sieves in Section~\ref{vsieve} are independent. The symbolic identities and exceptional lifted residues are verified in \texttt{check\_sixteen.py} and \texttt{check\_seventeen.py}.

\subsection*{Use of AI and verification}
ChatGPT and Codex assisted with mathematical exploration, proof drafting, code and checks. The computations certify the finite statements only through the arguments given here. The proofs have not been formally verified.
\end{document}